\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in,headheight=14pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[colorlinks=true,allcolors=black,linkcolor=black,citecolor=black,
  urlcolor=black,filecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Counterexamples to Amit's Identity-Fibre Conjecture at Every Prime, with a Class-Seven 38-Variable Witness and Small-Variable Thresholds},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\numberwithin{equation}{section}
\newcommand{\Fp}{\mathbb F_p}
\newcommand{\Ft}{\mathbb F_2}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\tr}{\operatorname{Tr}}
\newcommand{\cyc}{\mathrm{cyc}}
\newcommand{\dd}{\mathcal D}
\newcommand{\ww}{\mathsf w}
\newcommand{\inv}{^{-1}}
\newcommand{\one}{\mathbf 1}
\title{Counterexamples to Amit's Identity-Fibre Conjecture at Every Prime, with a Class-Seven 38-Variable Witness and Small-Variable Thresholds}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
We disprove Amit's identity-fibre conjecture by constructing, for
each prime $p$, a two-generator finite $p$-group $G$ and a
coefficient-free word $w_p$ in at most 56 variables with normalized
identity count $D=|G|\Pr_G(w_p=1)<3/5$. The same word gives
$D\to0$ on direct powers of $G$. By alternating pairs of tensor
positions we build determinant tests whose vanishing persists
through successive degrees. This yields class ten and order at
most $p^{54}$ for odd $p$, and class seven and order $2^{36}$ for
$p=2$. On the latter group an explicit 38-variable word gives
$D=28628176763/34359738368$.
Among laws on all its proper subgroups, the least arities for
$D<1$ and $D<3/5$ are 38 and 39 respectively.

We prove $D\ge1$ for two variables on every finite group and
$D\ge|G'/dG'|\operatorname{cp}(G/dG')$ for three variables on
finite metabelian groups, where $d$ is the gcd of the exponent
sums and $\operatorname{cp}$ denotes commuting probability.
In arbitrary arity $D\ge1$ for two-generator finite nilpotent
groups of class at most three and $p$-groups of order at most $p^5$.
Among finite nilpotent groups, precisely the abelian groups and
class-two groups with derived group of prime exponent satisfy
Ashurst's accumulation-point conjecture. For fixed finite $G$,
word probabilities have countable closure if $G$ is nilpotent
and are dense in $[0,1]$ otherwise.
\end{abstract}

\section{The identity fibre}

For a coefficient-free word $w$ in the free group on $k\ge1$
letters and independent uniform inputs in a finite group $G$, put
\[
 N_{G,w}(g)=\#\{\mathbf x\in G^k:w(\mathbf x)=g\},
 \qquad
 D_w(G)=\frac{N_{G,w}(1)}{|G|^{k-1}}=|G|\Pr_G(w=1).
\]
Amit conjectured that $D_w(G)\ge1$ for every finite nilpotent $G$
and every $w$. The fibre over $1$, always nonempty, should have
at least the mean size $|G|^{k-1}$, empty fibres included.

On abelian groups word maps are homomorphisms, so all nonempty
fibres have equal size. In class two a change of variables leaves a
homomorphism into $G'$ once we restrict one input to $G'$ and
fix one letter in each disjoint commutator pair. With two letters we
can make the second exponent sum zero. Setting the first letter to
$1$ then gives $|G|$ solutions on any finite group.

In our groups each layer increases $|G|$, but a word of top
degree imposes conditions only in the last layer. We alternate
pairs of tensor positions to impose determinant tests in several
degrees. In the binary construction, when a degree-six block test
or grouped scalar condition vanishes, its entire contribution
vanishes through degree seven, allowing us to reach class seven at
$p=2$; a separate sign-averaged mechanism reaches class ten at odd
primes.

\begin{theorem}[Class seven]\label{thm:seven}
There is a group $G_7$ on two generators, of order $2^{36}$ and
class exactly seven, and a single explicit word $w$ on 38 variables
such that
\begin{equation}\label{eq:headline}
 \Pr_{G_7}(w=1)=\frac{916101656416}{2^{76}},
 \qquad D_w(G_7)=\frac{28628176763}{34359738368}<1.
\end{equation}
The word is a law on every proper subgroup. Among words with this
property on $G_7$, the least arity giving $D<1$ is 38.
Adding the eleven minors in \eqref{eq:extra} gives a word
$w_2$ on 39 variables with
\[
 D_{w_2}(G_7)=\frac{15749569775}{34359738368}<\frac35.
\]
Within the same family of laws the least arity giving $D<3/5$ is 39.
\end{theorem}

The second word in Theorem~\ref{thm:seven} gives the first row
of the following table. At odd primes we shall give two words on
each group, one of least arity under the stated restriction and
one given by a direct formula.

\begin{theorem}[Every prime]\label{thm:all}
For each prime $p$ there is a two-generator group $G$ of order
$p^m$ and class exactly $n$, with a fixed word $w_p$ on $k$ variables
satisfying $D_{w_p}(G)<3/5$. The word is a law on every proper
subgroup, and $k$ is minimal for this inequality among such laws
on $G$. For odd primes the $k$-variable word is specified by
deterministic finite selection. The last column gives the arity
of a direct formula on the same group.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & $n$ & $m$ & $k$ & Direct formula\\
\midrule
2 & 7 & 36 & 39 & 39\\
3 & 10 & 54 & 56 & 141\\
5, 7 & 10 & 47 & 49 & 121\\
$\ge11$ & 10 & 45 & 47 & 115\\
\bottomrule
\end{tabular}
\end{center}
In particular, for each prime separately,
\begin{equation}\label{eq:inf}
 \inf_{\substack{H\ \mathrm{a\ finite}\ p\text{-}\mathrm{group}\\
                    \cl(H)\le10}} |H|\Pr_H(w_p=1)=0 .
\end{equation}
The same infimum is zero at any prescribed class $c\ge n$.
\end{theorem}

The infimum in \eqref{eq:inf} follows from a single example at
each prime. Evaluation in $G\times H$ is coordinatewise, so for any two
finite groups we have $D_w(G\times H)=D_w(G)D_w(H)$. Commutators in
individual coordinates show that each lower central term of a
direct product is the product of the corresponding terms. Thus
\[
 D_w(G_7^r)=\left(\frac{28628176763}{34359738368}\right)^r
 \longrightarrow 0,\qquad
 D_{w_p}(G^{2b})<(3/5)^{2b}<2^{-b}\quad(b\ge1).
\]
Only the base groups are required to have two generators.
Section~\ref{sec:count} also explains how to prescribe a larger
class. An independent construction in Section~\ref{sec:eight}
gives a class-eight group of order $2^{58}$ with a 62-variable word
of exact ratio $504172595461325/562949953421312$.

How few variables can a counterexample have if we drop the
condition on proper subgroups? For three variables, commuting
probability gives a lower bound as soon as the derived group is
abelian. We state it together with the results in arbitrary arity.

\begin{theorem}[Positive ranges]\label{thm:positive}
Let $d$ be the nonnegative gcd of the exponent sums of $w$, with
$d=0$ if all are zero.
\begin{enumerate}
\item For $k\le2$ one has $D_w(G)\ge1$ on every finite group.
For $k=3$ let $G$ be any finite metabelian group and write
$A=G'$ additively. With $\operatorname{cp}(H)=\Pr_H([y,z]=1)$
denoting commuting probability, we have
\begin{equation}\label{eq:ternary}
 D_w(G)\ \ge\ |A/dA|\,\operatorname{cp}(G/dA)\ \ge\ 1 .
\end{equation}
The second inequality is strict if $A/dA\ne1$. The estimate
includes all finite groups of class at most three.
For finite nilpotent $G$, if $k\le2$, or if $k=3$ and $G'$ is
abelian, then $D_w(G)=1$ exactly when $\gcd(d,|G|)=1$.
\item For arbitrary $k$ the bound holds in class at most two,
and in class three for all two-generator finite nilpotent groups.
For finite $p$-groups it holds in class three through order $p^7$
and in class four through order $p^5$, hence in all classes
through order $p^5$.
\item Let $G$ be a finite $p$-group with $G=HB$, where $H$ is
normal of class at most two and $B$ is abelian. Put $C=H'$,
written additively, and let $A[d]$ denote the subgroup killed
by $d$ in an abelian group $A$. The following bounds apply
independently.
\begin{equation}\label{eq:supplement}
 \begin{aligned}
 D_w(G)&\ge |(H/G')[d]|/|C| &&\text{if $C$ is elementary abelian},\\
 D_w(G)&\ge |(H/G')[d]|/|C/dC| &&\text{if $C$ is cyclic and central in $G$}.
 \end{aligned}
\end{equation}
In particular if $G/H$ is cyclic, $C$ is elementary abelian
and $\dim_{\Fp}(H/G')[p]\ge\dim_{\Fp}C$, then $D_w(G)\ge1$
for every $w$.
\end{enumerate}
\end{theorem}

\subsection{Historical context and method}

Ab\'ert~\cite{Abert} and Camina, I\~niguez and
Thillaisundaram~\cite{CIT} record Alon Amit's question about the
identity fibre. Levy~\cite[reference 1]{Levy} lists Amit's
\emph{On equations in nilpotent groups} as a manuscript in
preparation. Ashurst~\cite[Conjecture 6.2.1]{Ashurst} asked in her
thesis whether \emph{every nonempty} fibre has at least average
size. Camina, Cocke and Thillaisundaram~\cite[Theorem~A]{CCT}
proved this for finite $p$-groups with a cyclic maximal subgroup,
and a preprint of Zweiman~\cite[Theorem~1.1]{Zweiman} treats all
finite nilpotent metacyclic groups.

The distinction between the two questions is already visible in
class two. Wang and Zheng~\cite[Theorem~1.1]{WZ} give, at every
prime, examples in that class with a nonempty fibre smaller than
average over a nonidentity element. Yet the identity fibre in
class two always satisfies Amit's bound, as Levy~\cite{Levy} and,
independently, I\~niguez and Sangroniz~\cite{IS} proved.
Theorem~\ref{thm:seven} gives a deficit at $1$ itself.

How small can a nonempty fibre be when the group is fixed?
Nikolov and Segal~\cite{NS} showed that a finite group $G$ is
soluble precisely when $\Pr_G(w=1)$ has a positive lower bound
independent of $w$. A positive lower bound for $\Pr_G(w=g)$
uniform in $w$ and in all attained targets $g$ characterizes
nilpotence. In \eqref{eq:inf} we fix $p$ and $w_p$ and vary the
group $G$.

For each prime $p$ we can nevertheless find a finite
$p$-group $G$ on which the identity probabilities accumulate strictly
below $1/|G|$, even after arbitrarily many iterations of taking
accumulation points. The idea is to let several commutators
share their first letter. In Section~\ref{sec:limitsfixed} this
construction helps answer Ashurst's separate question about limits
of word probabilities.
Theorem~\ref{thm:density} settles her two density conjectures.
In the nilpotent case we use the bias theorem of Kaufman and
Lovett~\cite{KL}.

The two-variable case of Theorem~\ref{thm:positive} also follows
from Solomon's divisibility theorem~\cite{Solomon}. In class three
Hughes~\cite[Theorems~2 and~3]{HughesPairs} treats words with many
unit commutator pairs. The supplement to \S8 of his third-layer
preprint~\cite{HughesLayers} gives the three-letter bound in class
at most three. His Theorem~1 covers all words when each Sylow
third layer is cyclic or elementary abelian of rank two. This
includes class three through order $p^7$, as we check in
Section~\ref{sec:small}.

Our proofs are independent of these preprints. For three letters
we compare the number of solutions with the number of commuting
pairs in a quotient. This works for every finite metabelian group.
For arbitrary arity an abelian supplement allows us to reduce the
count to a quadratic map on a subgroup. This gives the result for
two generators in class three without any exponent restriction on
the third layer, and for class four through order $p^5$.

To see where the counterexamples come from, project the inputs to
columns in a plane. If all columns lie on a line, every determinant
vanishes. In our two-generator groups these are precisely the
tuples contained in a proper subgroup. Counting them already gives
the lower bound on arity in Section~\ref{sec:mass}. How many
solutions can we exclude among the tuples that generate the group?

By alternating two positions in a tensor, even nonadjacent ones,
we can insert the same determinant into many different brackets.
In the last degree the resulting commutators have no higher terms.
But then all the lower layers contribute to the group order without
supplying any further tests. In the binary model of
Section~\ref{sec:limits}, with relations confined to the last
degree, the degree bound on the resulting equations rules out a
deficit through class six. At odd primes the last-degree
construction in Sections~\ref{sec:patterns}--\ref{sec:norms} gives
much larger groups.

The smaller groups of Theorems~\ref{thm:seven} and~\ref{thm:all}
use earlier degrees as well. The difficulty is that a commutator
expression whose degree-six component vanishes may still cancel
another test in degree seven. In the binary construction a dependent
block raises the degree of its weight-six factors by at least two.
At odd primes a signed average over inversions lets us use degrees
eight, nine and ten together (Section~\ref{sec:survive}).

Section~\ref{sec:word} constructs the binary word, with coefficients
in Section~\ref{sec:scalar}. Section~\ref{sec:count} counts its
solutions, and Section~\ref{sec:lifts} shows how few solutions
survive the last central extension. Section~\ref{sec:ten} proves
the odd-prime case of Theorem~\ref{thm:all}. The proofs of
Theorem~\ref{thm:positive} occupy Sections~\ref{sec:arity}
and~\ref{sec:small}, with the supplement estimates in
Section~\ref{sec:criterion}. We return to the unrestricted minima
in Section~\ref{sec:limits}.

\section{Common algebra and counting conventions}\label{sec:common}

In our two-generator base constructions the generators have independent
linear terms. These give the plane on which we count solutions,
while the higher terms determine the order of the group. Let
$V=\Fp X+\Fp Y$ and truncate the free associative algebra
$\bigoplus_{i\ge0}V^{\otimes i}$, with concatenation product,
above degree $n$. If $J_i$ consists of terms of degree at least
$i$, the group $1+J_1$ has order $p^{\dim J_1}$, with inverses
given by a finite geometric series. We shall work with
\[
 P=\langle1+X,1+Y\rangle,\qquad P_i=P\cap(1+J_i),\qquad
 \pi(g)=(g-1)_1.
\]
The additive surjection $\pi$ onto $V$ survives all the quotients
we take. For $p\ge19$ we shall also use generators with the same
first components but different higher terms.

Our conventions are $[g,h]=ghg\inv h\inv$ in the group and
$[a,b]=ab-ba$ in the algebra, with brackets nested to the left.
For $g=1+a$, $h=1+b$ with $a\in J_i$, $b\in J_j$, we have
\[
 [g,h]-1=(ab-ba)g\inv h\inv,\qquad (1+a)^p=1+a^p.
\]
The first expression has degree at least $i+j$ and component
$[a_i,b_j]$ there. Products add components at a common positive
level. In particular $\gamma_i(P)\subseteq P_i$, where
$\gamma_1(P)=P$ and $\gamma_{i+1}(P)=[\gamma_i(P),P]$.
Components in degree $n$ are exact, central and additive.

Let $\dd_i$ be the linear map sending a string of length $i$ to
its left-nested bracket, and $L_i$ its image. All ordinary bracket
trees lie in $L_i$ by
$[a,[b,c]]=[[a,b],c]-[[a,c],b]$ and induction on the size of the
right factor. An $n$-fold group commutator on projected inputs
$v_1,\ldots,v_n$ equals
$1+\dd_n(v_1\otimes\cdots\otimes v_n)$. Thus a sum of tensors,
expanded in the input labels, gives a single word. We multiply
the corresponding commutators in lexicographic order of the
label sequences, raising each to the power in $0,\ldots,p-1$
representing its coefficient. Equivalently, a linear combination
in one position lifts to the product of the corresponding powers
of the input letters in increasing order.

For $\delta(u,v)=u_Xv_Y-u_Yv_X$ and $Z=[X,Y]$, alternation in
any two ordered positions gives
\[
 u\otimes v-v\otimes u=\delta(u,v)(X\otimes Y-Y\otimes X)
                     =\delta(u,v)Z .
\]
For disjoint pairs the determinants multiply, and a sum of
alternations gives the corresponding sum of determinants.
Here $X,Y$ describe the resulting tensor. No constants from the
group enter the word.

\subsection{Dimensions of the generated group}

To compute the order of $P$ we first work in the untruncated
algebra, extending $\Delta x=x\otimes1+1\otimes x$ multiplicatively
from the letters. A positive-degree element satisfying the same
coproduct rule is \emph{primitive}. The bracket of two primitives
and the $p$th power of a primitive
are primitive since the two tensor factors commute.
Write $d_p(a,b)$ for the primitive dimension with $a$ letters $X$
and $b$ letters $Y$. For $i=a+b>0$ define $\ww(a,b)$ recursively by
\begin{equation}\label{eq:witt}
 \binom{i}{b}=\sum_{e\mid\gcd(a,b)}(i/e)\ww(a/e,b/e).
\end{equation}
We set $\ww$ equal to zero at negative arguments and at $(0,0)$.

\begin{lemma}\label{lem:primitive}
The image of $P_i$ in degree $i\le n$ is the full primitive space,
with kernel $P_{i+1}$. Its bidegree dimensions satisfy
\begin{equation}\label{eq:primitive}
 d_p(a,b)=\sum_{p^j\mid\gcd(a,b)}\ww(a/p^j,b/p^j).
\end{equation}
For $p\nmid i$, $\dd_i/i$ projects onto the primitive space $L_i$.
In all characteristics the dimension of $L_i$ in bidegree $(a,b)$
is at most $\ww(a,b)$.
\end{lemma}

\begin{proof}
We first describe the primitives by means of an ordered basis.
Consider the span of the letters and the expressions obtained
from them by brackets, linear combinations within a bidegree
and $p$th powers of such homogeneous elements. For any ordered
bihomogeneous basis of this space, the ordered monomials with
multiplicities less than $p$ span the algebra. Indeed, we can
exchange inversions by
$ba=ab+[b,a]$ and collapse $p$ adjacent equal factors to their
$p$th power. Induction on length and then on inversions terminates.

To see independence, let $l$ be the largest length in a relation.
Iterating the coproduct into $l$ factors and projecting each to
positive degree kills all shorter products. At length $l$ each
multiset
contributes its distinct arrangements as basis tensors, each with
coefficient the product of the multiplicity factorials, nonzero
modulo $p$. Different multisets have disjoint supports. The constant
term is separate. This argument also excludes terms of maximal
length $l>1$ in the expansion of any primitive, so the chosen
space is the whole primitive space.

For $z=x^ay^b$ the bidegree contributes the factor
$((1-z^p)/(1-z))^{d_p(a,b)}$ to the Hilbert series
$1/(1-x-y)$. Taking formal logarithms over the rationals shows that
the exponents in the expansion as a product of
$(1-x^ay^b)^{-\ww(a,b)}$ satisfy \eqref{eq:witt}. Cancelling
the numerator factors gives \eqref{eq:primitive}.

To bound the group image above, substitute
$x\mapsto\Delta x+x\otimes x$ on letters in the tensor square
truncated by \emph{total} degree $n$. This sends each generator,
and hence $g\in P$, to $g\otimes g$. For $g\in P_i$ the doubled
letter cannot affect total degree $i$ in $g-1$. Comparison there
proves primitivity. Conversely, lift homogeneous expressions using
group commutators, powers and products. The leading-component rules
give all primitives. The kernel assertion follows from the
definition, so the dimensions add to $\log_p|P|$.

Finally let $S$ reverse a string and multiply by $(-1)^{\text{length}}$,
and let $N$ multiply by its length. For $\Delta z=\sum u\otimes v$,
one has $\sum S(u)v=0$ on nonempty strings, since appending $a$
changes that sum $T$ to $-aT+Ta$ starting at $1$. Thus appending
$a$ to a nonempty string changes $\sum S(u)N(v)$ to its right
bracket with $a$. On a letter it gives that letter, so this
operation is $\dd_i$. On primitives it acts by $i$, proving the
projection assertion. In characteristic zero the same ordered
basis proof with unrestricted multiplicities and brackets alone
gives dimension $\ww(a,b)$ for $L_i$. Reducing the integer
bracket matrix modulo $p$ cannot increase rank.
\end{proof}

\subsection{The mass forced by rank one}\label{sec:mass}

A word that vanishes whenever the projected inputs lie on a line
already has many solutions. Since a nonzero matrix of rank one
has a unique column line, the fraction of $2\times k$ matrices
over $\Fp$ of rank at most one is
\begin{equation}\label{eq:mass}
 \rho_{p,k}=\frac{1+(p+1)(p^k-1)}{p^{2k}} .
\end{equation}
For such a word we therefore have $D_w(G)\ge
p^m\rho_{p,k}$ when $|G|=p^m$. The probability of rank at
most one decreases with $k$, as we see by adjoining columns. At $k=m+1$ the
lower bound is still $1+1/p-p^{-m-1}>1$ for $m\ge1$.
Thus a strict deficit requires $k\ge m+2$.

For a two-generator finite $p$-group mapping onto $V$, this condition
on the word is equivalent to being a law on all proper subgroups.
Indeed a maximal subgroup acts on its left cosets with the number
of fixed cosets divisible by $p$. Besides its own coset there is
another fixed coset, giving a larger normalizer. By maximality the
subgroup is normal and its quotient has order $p$. There are at most
$p^2-1$ nonzero homomorphisms to the additive group of $\Fp$,
and the projection already supplies all of them. Thus the maximal
subgroups are precisely the preimages of the lines. The same
maximal-subgroup argument shows for every finite $p$-group that
lifts generating its abelianization generate the group.

\part{The class-seven witness and small arities}

\section{The binary quotient}\label{sec:seven}

For $p=2$ and $n=7$, Lemma~\ref{lem:primitive} gives
$|P|=2^{48}$. We shall impose relations in degrees six and seven
to bring the order down to $2^{36}$ while preserving the
commutators needed for the word.

The dimensions admit a direct check. In degree $i$ the column of
the reduced coproduct belonging to a string $s$ is the sum, over
nonempty proper subsets $U$ of its positions, of the basis vectors
$(s|_U,s|_{U^c})$. Both subsequences retain their original order
and repeated terms cancel in pairs. On the other hand, brackets
of earlier basis elements of total degree $i$, together for even
$i$ with squares of basis elements of degree $i/2$, span a
space of exactly the dimension of the kernel.
\begin{center}
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Degree & 1&2&3&4&5&6&7\\
\midrule
Reduced coproduct rank &0&1&6&10&26&53&110\\
Constructed dimension &2&3&2&6&6&11&18\\
\bottomrule
\end{tabular}
\end{center}
In binary elimination we pivot on the largest occupied bit. If
a column with that pivot is already stored, adding it lowers
the pivot or gives zero. We store each nonzero remainder at the
first unused pivot reached in this way. The distinct pivots give
independence, and each addition preserves the span.

\subsection{Relations in adjacent degrees}

A relation in degree six forces relations in degree seven by
commutation with the two generators. We describe the two spaces
together. For an ordered list $U=(U_0,\ldots,U_{s-1})$, let $U[m]$
denote the sum of the entries indexed by the set bits of $m$,
numbering bits from zero at the least significant end. In degree
six we use
\begin{align*}
 J&=[[Z,X],[Z,Y]],&
 F(a,b)&=[[Z,a,b],Z],\\
 H(a,b,c,d)&=[Z,a,b,c,d],&
 H_j&=H(Y^j,X^{4-j})\quad(0\le j\le4).
\end{align*}
Superscripts in argument lists denote repetitions. We also use
$F,H$ for the lists
\[
 F=(F(X,X),F(Y,X),F(Y,Y)),\qquad H=(H_0,\ldots,H_4).
\]
Set
\begin{align*}
 I&=([Z,X]^2,[Z,Y]^2),\qquad R=(H[6],H[12]),\\
 T&=(J,F_0,F_1,F_2,I_0,I_1,R_0,R_1,H_0,H_2,H_4),\\
 K_6&=\langle T[81],T[165],T[258],T[1024]\rangle .
\end{align*}
The maps we need in degree seven all come from
$[Z,u_1,u_2,u_3,u_4,u_5]$. For each indicated pair of tail
positions we sum independently over the placements $(X,Y)$ and
$(Y,X)$, filling the remaining positions with the free arguments
in order.
\begin{center}
\begin{tabular}{@{}ccc@{}}
\toprule
Map & Pairs in order & Free arguments\\
\midrule
$A$ & $(2,3),(4,5)$ & 1\\
$B$ & $(2,4),(3,5)$ & 1\\
$C$ & $(4,5)$ & 3\\
$D$ & $(3,4)$ & 3\\
\bottomrule
\end{tabular}
\end{center}
For each map $W$ with $s$ free arguments form the list
$W_j=W(Y^j,X^{s-j})$, $0\le j\le s$. A list in a sum of spaces
stands for its span. Define
\[
 K_7=[K_6,V]+\langle C[11]\rangle,\qquad L=K_7+A+B.
\]
The ranks below show which directions remain independent after
passing to the quotient. We shall also need to know how permuting
the free arguments changes a bracket.
\begin{center}
\begin{tabular}{@{}lr@{}}
\toprule
Space & Dimension\\
\midrule
$\langle T\rangle$ & 11\\
$K_6$ & 4\\
$K_6+\langle J\rangle+F+R$ & 10\\
$[K_6,V]$ & 7\\
$K_7$ & 8\\
$A+B$ & 4\\
$L$ & 12\\
$L+\langle C[6],C_0,C_3,D[6],D_0,D_3\rangle$ & 18\\
\bottomrule
\end{tabular}
\end{center}
\begin{equation}\label{eq:permutations}
\begin{aligned}
 D[11]&\in L+\langle D[6]\rangle,\\
 W(u_1,u_2,u_3)+W_j&\in A+B\qquad(W=C,D),\\
 H(u_1,u_2,u_3,u_4)+H_j&\in\langle J\rangle+F.
\end{aligned}
\end{equation}
In the last two lines $u_i\in\{X,Y\}$ and $j$ counts the $Y$'s.
In these calculations we index strings by $X=0,Y=1$ with the
first letter most significant. Occupied bits $i,j$ in factors
of degrees $a,b$ contribute to bit $2^b i+j$ of their product
and to both this bit and $2^a j+i$ of their bracket, with
addition modulo two. Elimination on the resulting lists gives the
ranks in the table. In each inclusion adjoining the vector leaves
the rank unchanged, for all eight or sixteen strings in the two
permutation assertions. The functions \texttt{algebra} and
\texttt{primitive\_check} carry out these calculations.

We lift the four displayed generators of $K_6$ to $P_6$ by
replacing letters by generators, brackets by commutators,
squares by group squares and sums by ordered products. Let $N$
be generated by the four lifts and $1+K_7$. The latter
lies in $P_7$ by Lemma~\ref{lem:primitive}. The generators commute
and square to one. Commutators with $P$ lie in $1+[K_6,V]$, so
$N$ is normal. Independence in degree six gives
$N\cap P_7=1+K_7$ and $|N|=2^{4+8}=4096$. Thus
\[
 G_7=P/N,\qquad |G_7|=2^{36}.
\]
The nonzero class of $A_0$ modulo $K_7$ is a sum of length-seven
brackets, so a length-seven commutator survives. This proves exact
class seven. The projection onto $V$ descends and each vector has
$2^{34}$ lifts.

\section{Six rank tests and eleven scalar conditions}\label{sec:word}

For the 38-variable word, every array whose columns lie on a
line must be a solution. We first allow a separate line for each
block, then impose eleven scalar conditions across the blocks.
The six consecutive blocks have sizes $5,5,7,7,7,7$. In a block of
size $s$ we number the columns $v_i$ from zero and read the two
rows $a,b$ as
$s$-bit integers, with bit $i$ belonging to column $i$.
The following binary linear map acts on each row.
\[
 S_s(x)=(2x\bmod 2^s)\mathbin{\mathrm{xor}}
 \begin{cases}
 0 & x<2^{s-1},\\
 5 & x\ge2^{s-1},\ s=5,\\
 3 & x\ge2^{s-1},\ s=7 .
 \end{cases}
\]
We write $\sum_{\cyc}$ for the sum over $(S_s^j a,S_s^j b)$
with $0\le j<2^s-1$. At each step $\delta_{ij}=\delta(v_i,v_j)$
refers to the current columns. We regard $v_i$ as a linear
polynomial in the commuting variables $X,Y$ and record coefficients
by a mask in the ordered basis $X^{r-i}Y^i$, $0\le i\le r$.
The three sums we need are
\begin{equation}\label{eq:cyclic}
\begin{aligned}
 U_5&=\sum_{\cyc}\delta_{13}\delta_{02}v_4,\\
 U_7&=\sum_{\cyc}\bigl(\delta_{24}\delta_{45}\delta_{12}v_0+
                        \delta_{01}\delta_{46}\delta_{23}v_4\bigr),\\
 Q_7&=\sum_{\cyc}\bigl(\delta_{23}\delta_{26}v_0v_3v_5+
                        \delta_{04}\delta_{02}v_2v_3v_6\bigr).
\end{aligned}
\end{equation}

\begin{lemma}\label{lem:cyclic}
$U_s=0$ exactly at rank at most one. The mask $Q_7$ lies in
$\langle6,11\rangle=\{0,6,11,13\}$ exactly at rank at most one,
and there it is zero.
\end{lemma}
\begin{proof}
On a dependent pair of rows every determinant vanishes. To check
the converse we evaluate the sums on all row pairs, with the
following results.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$s$ & Row pairs & Rank $\le1$ & $U_s=0$ & $Q_7\in\langle6,11\rangle$
& Disagreements\\
\midrule
5 & 1024 & 94 & 94 & --- & 0\\
7 & 16384 & 382 & 382 & 382 & 0\\
\bottomrule
\end{tabular}
\end{center}
For each pair $0\le a,b<2^s$ the sums start at zero. At each of
the $2^s-1$ steps we read the current columns, add the summands
in \eqref{eq:cyclic} by exclusive or and apply $S_s$ to both rows.
A determinant is one precisely for distinct nonzero columns.
The product of masks $u,v$ is the exclusive or of $2^i v$ over
the set bits $i$ of $u$. The last column compares each test with
the condition $a=0$ or $b=0$ or $a=b$ on the original rows.
Since rotation preserves the sums, \texttt{cycle} need only visit
each orbit once. It checks that the period is $2^s-1$ away from
$(0,0)$ and that the orbits exhaust all pairs.
\end{proof}

\subsection{From blocks to group words}

The first two blocks pose the main difficulty. Their tests must
be visible in degree six, yet a dependent block must contribute
nothing in degree seven, whatever the lifts of its columns.

A transformed column in \eqref{eq:cyclic} is a fixed binary sum
of original columns. Its lift is the product of the corresponding
input letters, with $1$ for the empty product. Unless explicitly
specified, indices are increasing and placements, subsets and
products are ordered lexicographically. We use the same symbols
for columns and their lifts and write $c(a,b)=[a,b]$ for a group
commutator. The following rules apply term by term, and all the
resulting factors start in degree at least six.

For a term $\delta(a,b)\delta(u,v)z$ of $U_5$ the two blocks use,
respectively,
\begin{equation}\label{eq:five}
 [[c(a,b),z,z],c(u,v)],\qquad
 [c(a,b),u,v,uv,z].
\end{equation}
Here $uv$ is the product of the word lifts. The first component
in degree six is $\delta(a,b)\delta(u,v)F(z,z)$. Since
$[Z,u,v]+[Z,v,u]=[Z,[u,v]]=0$ on the plane, $F$ is symmetric.
Thus $F(z,z)=xF_0+yF_2$ for $z=xX+yY$.
The second component is $\delta(a,b)H(u,v,u+v,z)$. Modulo
$\langle J\rangle+F$, equation~\eqref{eq:permutations} allows
commutative multiplication of the four arguments. The product
$uv(u+v)$ in this polynomial space is zero for dependent $u,v$
and $XY(X+Y)$ otherwise. Multiplying by $z$ gives the latter
case $xR_0+yR_1$. Hence the two blocks record $U_5$ in distinct
planes, the second modulo $\langle J\rangle+F$.

If a block has rank at most one, each commutator of two lifted
columns starts in degree at least three. The first expression of
\eqref{eq:five} then has weight at least $3+1+1+3=8$. In the
second, at least one of $u,v,uv$ has zero linear part, so the
weight is again at least eight. In both cases the actual word is
$1$ for every lift.

The remaining four blocks use only degree seven. Blocks three
and four realize $U_7$ through $A$ and $B$ respectively, and
blocks five and six realize $Q_7$ through $C$ and $D$ respectively.
In each summand the first determinant comes from replacing the
initial $Z$ by $c(a,b)$. The remaining determinants occupy the
designated pairs in order. Multiplying the bracket words over
both orders of the columns in each pair gives the desired
alternation by Section~\ref{sec:common}. The free arguments occur
in the order of \eqref{eq:cyclic}. These contributions are exact
in degree seven. By \eqref{eq:permutations} the last two reduce
modulo $A+B$ to $C[Q_7]$ and $D[Q_7]$. On a dependent block every
summand vanishes even before we pass to the quotient.

\subsection{The coefficient table}\label{sec:scalar}

The block conditions alone allow the lines of different blocks
to vary independently. To impose the further conditions we number
the original 38 columns globally as $u_1,\ldots,u_{38}$ and list
their 703 pairs $i<j$ in lexicographic order starting at index
zero. In the formulas
\[
 b=\left\lfloor\sqrt{2^{1+22\cdot703}}\right\rfloor,\qquad
 \lambda_a=\sum_{i<j}e_{a,ij}\delta(u_i,u_j)\quad(1\le a\le11),
\]
the coefficient $e_{a,ij}$ for pair number $l$ is bit $11l+a-1$
of $b$, counted from the least significant bit. The 703 groups
of eleven bits thus exclude the leading bit. This fixes the word
$w$. For $w_2$ the six blocks stay the same, and the extra column
enters only through the replacement
\begin{equation}\label{eq:extra}
 \lambda_a^+=\lambda_a+\delta(u_a,u_{39})\qquad(1\le a\le11).
\end{equation}
In either list we group the tests $\lambda$ consecutively in
sets of sizes $3,2,3,3$. A single bit records whether any test
in a given set is nonzero, since over the binary field
\begin{equation}\label{eq:boolean}
 1+\prod_i(1+\lambda_i)
  =\sum_{\varnothing\ne S}\prod_{i\in S}\lambda_i .
\end{equation}
Here $S$ runs over the nonempty subsets of the set in question.
For each monomial we list its indices increasingly and repeat the
least index at the end until the list has the full set size.
This leaves the binary product unchanged. If $c_\lambda$ denotes
the product of $c(u_i,u_j)$ over the supported pairs of $\lambda$,
its degree-two term is $\lambda Z$.

The first three tests will contribute in the direction $J$.
For each product $\lambda\mu\nu$ we multiply, over the supported
pairs $(i,j)$ of $\nu$, the commutators
\[
 [[c_\lambda,u_i],[c_\mu,u_j]].
\]
The degree-six output is $\lambda\mu\nu J$, by alternation of the
two arguments on the plane. If all three tests vanish, both
$c_\lambda,c_\mu$ start in degree at least three and the output
has weight at least eight.

The next two tests must give another direction in degree six.
For each supported pair $a,b$ of $\lambda$ let $c=c(a,b)$.
The product $E_\lambda$ of $[c,a,a][c,a,b][c,b,b]$ over these
pairs has degree-four term
\[
 \lambda\bigl([Z,X,X]+[Z,X,Y]+[Z,Y,Y]\bigr).
\]
A dependent pair contributes zero. For an independent pair the
commutative expression $a^2+ab+b^2$ is $X^2+XY+Y^2$, invariant
under interchange and addition of one basis vector to the other.
The bracket tails are symmetric as in \eqref{eq:five}.
The word $[E_\lambda,c_\mu]$ for $\lambda\mu$ therefore has
degree-six term $\lambda\mu F[7]$, and when both
tests vanish its weight is at least $5+3=8$.

For the last two sets of three we can work in degree seven,
using $W=C,D$ respectively. In the expansion of $\lambda\mu\nu$
over supported pairs, the first two pairs supply the initial
and designated determinants. For the third pair $a,b$ we multiply
the three words with free triples $(a,a,a)$, $(b,b,b)$ and
$(ab,ab,ab)$. The identity
\begin{equation}\label{eq:cube}
 a^{\otimes3}+b^{\otimes3}+(a+b)^{\otimes3}
   =\delta(a,b)\sum_{0\ne v\in V}v^{\otimes3}
\end{equation}
follows by listing the three nonzero vectors in the independent
case and cancelling in the dependent case. The degree-seven result
is exactly $\lambda\mu\nu\Theta_W$, where
$\Theta_W=\sum_{v\ne0}W(v,v,v)$. Modulo $A+B$ this is the direction
$W[6]$ since $X^3+Y^3+(X+Y)^3=X^2Y+XY^2$.

We can now read off the identity fibre by separating the
contributions in each degree.

\begin{proposition}\label{prop:equivalence}
Multiply the six block words then the four set words in order.
The resulting coefficient-free word equals $1$ in $G_7$ precisely
when all six projected blocks have rank at most one and all eleven
scalar tests vanish. This holds for both coefficient lists.
\end{proposition}
\begin{proof}
Suppose the product is trivial. We can isolate the second block
by reducing in degree six modulo $K_6+\langle J\rangle+F$.
The two $R$ directions are independent there, so block two
has rank at most one and disappears entirely. The four directions
$F_0,F_2,F[7],J$ are independent modulo $K_6$ by the dimension
table in Section~\ref{sec:seven}. This forces the rank condition
on block one and zero for the first two set bits. Equation
\eqref{eq:boolean} forces all five tests to vanish. The weight-eight
estimates now show why it was important to keep track of the lifts.
All these words are trivial, so they leave no term in degree seven.

We can therefore work in degree seven modulo $L+\langle C[6],D[6]\rangle$.
For both $C$ and $D$ the masks 6 and 11 vanish there by
\eqref{eq:permutations} and the definition of $K_7$. Masks
$1,8,6,11$ form a basis of four-bit vectors. The last rank in
the table shows that the images of masks 1 and 8 give independent
planes for $C,D$. Lemma~\ref{lem:cyclic} now forces blocks five
and six to disappear. Next the two $\Theta_W$ are independent
modulo $L$, forcing the remaining six tests to vanish. Finally
$A_0,A_1,B_0,B_1$ are independent modulo $K_7$, so blocks three
and four have rank at most one. Conversely, the stated conditions
kill each contribution in the group.
\end{proof}

\section{Exact counts in class seven}\label{sec:count}

Proposition~\ref{prop:equivalence} reduces the count to a question
about binary matrices. Before evaluating the fixed coefficients,
it is instructive to see why eleven tests suffice. Write
$\rho_s=\rho_{2,s}=(3\cdot2^s-2)/4^s$. Suppose the eleven tests
have independent uniform coefficients on all pairs of $k=38$ or
$39$ columns. On a matrix of rank two some minor is one, so
toggling its coefficient in each test gives eleven independent
fair bits. At rank at most one all tests vanish. Thus the mean
normalized count is
\begin{equation}\label{eq:mean}
 2^{36}\left(\rho_k+
      \frac{\rho_5^2\rho_7^4-\rho_k}{2^{11}}\right)
 =
 \begin{cases}
 938088682531873/1125899906842624 & k=38,\\
 2064329503590529/4503599627370496 & k=39 .
 \end{cases}
\end{equation}
The two means in \eqref{eq:mean} are below $21/25$ and $3/5$
respectively. This alone proves existence. To obtain the exact
ratios in Theorem~\ref{thm:seven} we now count the zeros of the
two specified lists.

\subsection{A character sum on the block lines}

A nonzero block of rank one lies on a unique line, whereas the
zero block lies on all three. Its rank-at-most-one indicator is
therefore the sum of the three line indicators minus twice the
all-zero indicator. Expanding the product over the six blocks
gives a sum over colourings in $\{0,1,2,3\}^6$. Each block is
assigned zero or one of the three nonzero vectors, with weight
$(-2)^{n_0}$ for $n_0$ zero blocks. At the active
positions $i\in U$ put $u_i=x_i v_{c_i}$ for a free bit $x_i$
and the assigned vector $v_{c_i}$. Then
$\delta(u_i,u_j)=\one_{c_i\ne c_j}x_ix_j$.

For $t=(t_1,\ldots,t_{11})\in\Ft^{11}$ let
$e_{ij}=\sum_a t_a e_{a,ij}$. For 38 inputs the combined test is
\[
 q_t=\sum_{\substack{i<j\\i,j\in U}} e_{ij}\one_{c_i\ne c_j}x_ix_j .
\]
For 39 inputs write $u_{39}=x_*X+y_*Y$ and add
\[
 \sum_{a\in U\cap\{1,\ldots,11\}} t_a x_a
       \bigl((v_{c_a})_X y_*+(v_{c_a})_Y x_*\bigr)
\]
to $q_t$. Equivalently, the free column gives two extra bit
positions on lines $X,Y$, both with edge coefficients $t_a$ to
the first eleven positions and with no edge between them. The
column itself is unrestricted.

In both cases we sum $(-1)^{q_t}$ over the free bits and all
$2^{11}$ choices of $t$ and divide by $2^{11}$. This counts
simultaneous zeros, since any nonzero test pairs opposite signs.
Each count enters with its colouring weight. We may group the
colourings into orbits under permutations of the lines, since
every such permutation comes from a determinant-one change of
basis, which also permutes the values of the free column.

The character sum admits a short recurrence, used in
\texttt{count}. After reducing $x_i^2=x_i$, we can isolate any
quadratic edge by writing $q=xy+xf+yg+h$ with $f,g$ affine and
$h$ quadratic in the remaining variables. Summing over $x$
forces $y=f$, giving twice the sum for $h+fg$. When no edge
remains, a nonconstant affine function gives zero and a constant
gives its sign times two to the number of variables. If at most
two lines occur, we may take them as axes and evaluate the sum
directly. For $q=u^{\mathsf T}Mv$ summation over $v$ gives
$2^{\dim u+\dim v-\rk M}$ after summing over $u$. The 39-variable
case has one extra free bit on each axis.

\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
Lines among six blocks & Orbits & Signed count for $w$ & Signed count for $w_2$\\
\midrule
0 & 1   & 64 & 256\\
1 & 63  & 680527915008 & 1361799969504\\
2 & 301 & 161643069648 & 367207618656\\
3 & 350 & 73930671696  & 286937342784\\
\midrule
Total & 715 & 916101656416 & 2015944931200\\
\bottomrule
\end{tabular}
\end{center}
The counts include orbit multiplicities. Equal projection fibres
give the probability by division by $4^k$. Multiplying by $2^{36}$
proves the two exact ratios of Theorem~\ref{thm:seven}.
For $w$ there are $824633720829$ rank-one solutions, one zero
array and $91467935586$ rank-two solutions.

Both words vanish on rank-at-most-one projections by
Proposition~\ref{prop:equivalence}. Section~\ref{sec:mass} gives
the lower bound 38 for strict deficit and
$2^{36}\rho_{38}=3/4-2^{-39}>3/5$. This proves both conditional
minima. In particular no variable of either word is inessential,
since one could then substitute $1$ and retain the same ratio.
Each maximal subgroup of $G_7$ has normalized count $2^{35}$ for
these words.

For any prescribed class $c>n$ in Theorem~\ref{thm:all}, take
$G^r\times P(c)$, where $P(c)$ is the group of
Section~\ref{sec:common} over $\Fp$ truncated at $c$. The
bracket of $X$ followed by $c-1$ copies of $Y$ has coefficient
one at $XY^{c-1}$ by induction. Thus $P(c)$ has class $c$,
and its fixed factor in the normalized count does not affect
convergence to zero. This also applies to the 38-variable
word for $p=2$. Replacing a letter by a product of fresh
letters preserves uniformity, giving all larger arities.

\section{Small arities}\label{sec:arity}

The arity bounds just proved depend on the word being a law on
every proper subgroup. We now drop that hypothesis. Swapping two
letters, inverting one or multiplying one by a power of another
induces a bijection on input tuples. On exponent sums these moves
implement the Euclidean algorithm, so we may arrange the sums as
$(d,0,\ldots,0)$. In one variable the identity is a solution.
In two variables setting the first input to $1$ leaves a
one-letter word of exponent zero. This gives at least $|G|$
solutions on any finite group.

\subsection{Three variables and an abelian derived group}

With three letters the same substitution leaves a word in the
derived subgroup. If $A=G'$ is abelian, we can allow $x$ to range
over $A$ in $w(x,y,z)$ and compare the resulting count with the
number of pairs commuting modulo $dA$.

We write $A$ additively. For fixed cosets $Ay_0,Az_0$ let
$y=a y_0$, $z=b z_0$ with $a,b\in A$. The conjugations
$\alpha,\beta$ on $A$ by $y,z$ depend only on the two cosets
and commute because $[y,z]\in A$. Put
\[
 I=(1-\alpha)A+(1-\beta)A,\qquad c_0=[y_0,z_0].
\]
Multiplication gives
$[y,z]=c_0+(1-\beta)a+(\alpha-1)b$, uniform on $c_0+I$.

There are commuting endomorphisms $P_*,Q_*$ of $A$, integer
linear combinations of products of $\alpha^{\pm1},\beta^{\pm1}$,
such that
\begin{equation}\label{eq:operators}
 w(x,y,z)=P_*x+Q_*[y,z],\qquad (P_*-d\id)A\subseteq I.
\end{equation}
Indeed, moving the occurrences of $x^{\pm1}$ to the left
conjugates them by prefixes in $y,z$. Each conjugation acts
trivially on $A/I$, and the signs sum to $d$. The remaining word
has both exponent sums zero and hence is a product of conjugates
of $[y,z]^{\pm1}$, since imposing $[y,z]=1$ collects both letters
into their powers. This gives \eqref{eq:operators}. Both operators
preserve $I$ and $dA$.

Let $B=dA+I=P_*A+I$. If $c_0\in B$, write $c_0=P_*s+t$ with
$t\in I$. Then $Q_*c_0=P_*Q_*s+Q_*t$. For independent uniform
$x,a,b\in A$ the output is uniform on
$Q_*c_0+P_*A+Q_*I$, a coset now containing zero, of size at most
$|B|$. Meanwhile the conditional probability of $[y,z]\in dA$
is zero if $c_0\notin B$, and otherwise is
$|I\cap dA|/|I|=|dA|/|B|$. Thus for each coset pair, with
$x\in A$, the probability of a solution is at least the probability
of commuting modulo $dA$ divided by $|dA|$. Averaging over the
coset pairs and multiplying by the probability $|A|/|G|$ of
restricting $x$ to $A$ proves the first inequality in \eqref{eq:ternary}.

In any finite group $H$ the conjugacy class of $y$ lies in $H'y$
and has size $|H|/|C_H(y)|$. A uniform $z$ therefore commutes
with $y$ with probability at least $1/|H'|$. Averaging is strict
when $H'\ne1$, by $y=1$. Apply this to $H=G/dA$, with
$H'=A/dA$, to complete \eqref{eq:ternary}. If $\cl(G)\le3$,
then for each $u\in G'$ the map $g\mapsto[u,g]$ is a homomorphism
to the centre and kills $G'$. Hence $G'$ is abelian. In particular,
\eqref{eq:ternary} recovers the three-letter bound of
Hughes~\cite[supplement to \S8]{HughesLayers} in class at most
three without any restriction on the third layer.

\subsection{Equality in the small-arity bounds}

For finite nilpotent groups, Cocke and Ho (2019) proved that
$\gcd(d,|G|)=1$ implies uniformity in every arity, even with
parameters~\cite[Lemma~7 in the author version]{CH}. The exponent
and the order of a finite group have the same prime divisors.
Our converse in part~1 of Theorem~\ref{thm:positive} assumes
only equality at the identity, $D_w(G)=1$.

For completeness, let $G$ be nilpotent with $\gcd(d,|G|)=1$.
In any arity we fix all inputs except the first and solve for a
prescribed target. Since the centre of a nontrivial nilpotent
group contains the last nontrivial lower central term,
induction on the order gives a unique solution modulo the
centre. On a central lift $x\mapsto xu$ the value is multiplied
by $u^d$, a bijection on the centre by an inverse exponent modulo
$|G|$. The trivial group starts the induction, so the distribution
is uniform.

Conversely if $p\mid\gcd(d,|G|)$ there is an element of order $p$.
Indeed rotation on the $|G|^{p-1}$ product-one lists of length
$p$ has orbits of size $p$ except for constant lists, so there is
a nonidentity constant list. Using its entry first and identities
elsewhere gives an extra solution for one or two letters.
For three letters with $G'$ abelian, strictness already follows
if $A/dA\ne1$. Otherwise multiplication by $d$ is bijective on
$A$. The order-$p$ element lies outside $A$ and gives an extra
solution beyond those counted with $x\in A$. This proves the first
part of Theorem~\ref{thm:positive}.

In fact the first inequality of \eqref{eq:ternary} holds with
any abelian normal subgroup in place of $A$. It suffices to
retain pairs of cosets commuting in $G/A$, since only those
can contribute to $\operatorname{cp}(G/dA)$. On such pairs
$[y,z]\in A$ and the same operators commute. The comparison
with $1$ uses $A=G'$.

\section{Lifting identity fibres}\label{sec:lifts}

The preceding comparison counts solutions over a particular
set of cosets. To locate a possible loss in passing from a
quotient to the group, we need to know exactly which solutions
lift and how many lifts each admits.

\subsection{An exact test over the abelianization}

Suppose $A=G'$ is abelian, $Q=G/A$ and $s(q)$ represents $q\in Q$.
Write $\alpha(q)$ for its action by conjugation on $A$. With the
normalized exponent sums, only tuples in
$\mathcal T=Q[d]\times Q^{k-1}$ can give a solution, where
$Q[d]=\{q:q^d=1\}$. Write the word as a sequence
$x_{i_j}^{\epsilon_j}$ with $\epsilon_j=\pm1$. For $\mathbf q\in
\mathcal T$ let $p_j$ be the product of the first $j$ substituted
letters in $Q$, starting at $p_0=1$. Define
\begin{align*}
 c(\mathbf q)&=w(s(q_1),\ldots,s(q_k)),\\
 M_i(\mathbf q)&=\sum_{j:\,i_j=i,\,\epsilon_j=1}\alpha(p_{j-1})
       -\sum_{j:\,i_j=i,\,\epsilon_j=-1}\alpha(p_j),\\
 W(\mathbf q)&=\sum_i M_i(\mathbf q)A .
\end{align*}
Call a tuple blocked when $c(\mathbf q)\notin W(\mathbf q)$.
Substituting $a_i s(q_i)$ and moving the $A$ factors left gives
$c(\mathbf q)+\sum_i M_i(\mathbf q)a_i$. An inverse contributes
$-a_i$ after the inverse representative, explaining the negative
prefix index. The distribution is uniform on the resulting coset,
and changing representatives translates its offset by an element
of $W(\mathbf q)$. Consequently
\[
 D_w(G)=|Q|^{1-k}\sum_{\mathbf q\ \mathrm{unblocked}}[A:W(\mathbf q)] .
\]
In particular the exact condition for $D_w(G)<1$ is
\begin{equation}\label{eq:blocked}
 \#\{\mathrm{blocked\ tuples}\}>
 (|Q[d]|-1)|Q|^{k-1}+
 \sum_{\mathbf q\ \mathrm{unblocked}}\bigl([A:W(\mathbf q)]-1\bigr).
\end{equation}
For class at most three, $T_q=\alpha(q)-\id$ takes values in
$[A,G]$, which is central. Thus $T_qT_r=0$ and $T_{qr}=T_q+T_r$.
Each $M_i$ reduces to $e_i\id+T_{z_i}$, with $e_i$ the exponent
sum and $z_i$ the product of positive prefixes divided by that
of negative prefixes. This works also for non-elementary layers.

\subsection{Central steps and an example}

For a central subgroup $Z$ the obstruction to lifting has a
particularly simple form. A solution in $(G/Z)^k$ determines an
element of $Z/Z^d$, namely the class of the value of any lift,
where $Z^0=\{1\}$. Indeed, changing the lifts multiplies the value
by a homomorphism from $Z^k$ with image exactly $Z^d$ by the gcd
identity. A trivial class therefore gives $|Z|^k/|Z^d|$ successful
lifts, and any other class gives none. If $h$ is the fraction
of quotient solutions with trivial class, then
\begin{equation}\label{eq:central}
 D_w(G)=D_w(G/Z)|Z/Z^d|h .
\end{equation}
For nilpotent $G$ put $B_0=G''$, $B_{i+1}=[B_i,G]$ until $B_s=1$.
Applying this formula to $Z_i=B_i/B_{i+1}$ inside $G/B_{i+1}$,
with $h_i$ the corresponding fractions, gives
\[
 D_w(G)=D_w(G/G'')\prod_{i=0}^{s-1}|Z_i/Z_i^d|h_i .
\]
All factors are positive since the identity tuple is a solution.
For a ternary failure $G''$ must be nontrivial, and the product
must be smaller than $1/D_w(G/G'')\le1$. Thus some step loses
more than its index factor recovers.

In the class-seven example the last central step already accounts
for the deficit. For the 38-variable word $w$ let $Z_*=P_7N/N$
of order $2^{10}$ and $H=G_7/Z_*$ of order $2^{26}$. Only the
first two blocks and the first five scalar conditions survive,
by the degree-six proof
of Proposition~\ref{prop:equivalence}. Setting the first row of
the first ten columns to zero costs $2^{-10}$. Given the first
row, the five conditions on the second are homogeneous linear
equations. Hence $D_w(H)\ge2^{11}$.

For the exact count we expand the two line indicators as in
Section~\ref{sec:count}. Since at most two lines occur, we can
take them as coordinate axes. Let $U,V_*$ be the allowed positions
of the first and second row bits, both unrestricted outside the first
ten columns. For
each of the 32 sums of the first five tests let $M$ be its symmetric
zero-diagonal coefficient matrix. Its bilinear character sum is
$2^{|U|+|V_*|-\rk M_{U,V_*}}$, even when the sets overlap.
Averaging the 32 sums and adding the 16 colouring contributions
with weights $(-2)^{n_0}$ gives
\[
 B=19896903947687821312,\qquad
 D_w(H)=B/2^{50}=\frac{296486972983}{16777216}.
\]
Since all exponent sums vanish, either every lift of a quotient
solution succeeds or none does. The fraction that lift is
\[
 h=\frac{916101656416}{B}
   =\frac{28628176763}{621778248365244416}<2^{-24}.
\]
The factor $2^{10}h$ in \eqref{eq:central} turns this large quotient
count into \eqref{eq:headline}.

\part{Counterexamples at every prime and bounds in small groups}

\section{An independent binary construction in class eight}\label{sec:eight}

The class-seven construction needs the degree-six block tests and
grouped scalar conditions, when zero, to leave no degree-seven
term. How far can one get using only the last degree? We give an
independent binary example with $p=2$ and $n=8$.
For a string $s$ on $X,Y$ let $[s]$ denote its left-nested bracket
or the corresponding commutator on the two group generators.
We first factor out the normal closure in $P$ of
\begin{equation}\label{eq:eightrel}
 [YXXXX]\,[YXYXX]\,[YXYYY],\qquad
 [YXXXXXX]\,[YXYXXXX],\qquad [YXYXXXY].
\end{equation}
We also factor out a complement of $L_8$ in the primitive space
in central degree eight. To specify it uniquely, we construct
bases in increasing degree, eliminating all left brackets in
lexicographic order, followed in even degree by the squares of
the earlier half-degree basis in pivot insertion order. In this
independent binary calculation alone the first letter is the low
bit, with $X=0,Y=1$. We store remainders at the largest bit.
The six squares of the degree-four basis span the desired
complement, since each increases the rank when appended to $L_8$.

\begin{center}
\begin{tabular}{@{}lrrrrrrrr@{}}
\toprule
Degree & 1&2&3&4&5&6&7&8\\
\midrule
Primitive dimension &2&3&2&6&6&11&18&36\\
Relations from \eqref{eq:eightrel} &0&0&0&0&1&2&6&11\\
\bottomrule
\end{tabular}
\end{center}
The second row starts with the sum of the three degree-five
brackets. Each subsequent space is obtained by bracketing the
preceding one on the right with $X$ and $Y$ and, in degree seven,
adjoining the two further relator vectors. The dimension there increases
from four to six. In degree eight the resulting space, here denoted
$K_8$, lies in $L_8$ of dimension 30 by left-bracket elimination.

The repeated right commutators of the relators with the generators
through degree eight, together with the relators themselves, generate
their normal closure. This subgroup is stable under conjugation by
the generators and hence by their inverses by finiteness. It is
elementary abelian in $1+J_5$. Through degree seven the numbers of
listed vectors equal the ranks, so no lower combination creates an
extra higher relation. Degree eight has no higher terms.
The resulting group $G_8$ has
\[
 \log_2|G_8|=(48-1-2-6)+(30-11)=58 .
\]
The surviving length-eight brackets give class eight and the
projection to $V$ requires both generators.

\subsection{A seven-column test over a field}

Here the dependence of two binary rows can be detected by a
trace calculation. We read the rows $x,y$ of seven bits as
elements of $F=\Ft[\zeta]/(\zeta^7+\zeta+1)$ in increasing powers
of $\zeta$. Multiplication by $\zeta$ shifts left, taking exclusive
or with 131 when bit six was set. Starting at 1, this visits all
127 nonzero residues before returning, so $F$ is a field. Define
\begin{equation}\label{eq:trace}
\begin{aligned}
 B_s&=x^{2^s}y^{2^{s+1}}+x^{2^{s+1}}y^{2^s},\qquad C=B_1B_3B_5,\\
 f(x,y)&=(\tr(xC),\tr(yC)),\qquad
 \tr(v)=\sum_{a=0}^6v^{2^a}.
\end{aligned}
\end{equation}
We have $f(x,y)=0$ precisely for dependent binary rows.
For nonzero $x$ we may divide both rows by $x$ without
changing $f$, since the total degree is $1+2+4+8+16+32+64=127$.
For $x=1$ and $y$ ranging over the 128 residues, evaluation of
$C=\prod_{s=1,3,5}(y^{2^s}+y^{2^{s+1}})$ gives the four values
of $2\tr(C)+\tr(yC)$ with multiplicities $(2,42,42,42)$.
The zeros occur at $0,1$. Since $x=0$ always gives zero, the
full zero count is $128+127\cdot2=382$.

For columns $u_i=(x_i,y_i)$ with $0\le i<7$ one has
\[
 B_s=\sum_{i<j}
 \bigl((\zeta^i)^{2^s}(\zeta^j)^{2^{s+1}}
      +(\zeta^j)^{2^s}(\zeta^i)^{2^{s+1}}\bigr)\delta(u_i,u_j).
\]
Expanding the three factors and the final row factor in
\eqref{eq:trace} and taking traces of the coefficients expresses
$f$ as a binary sum of columns times products of three determinants.
In particular every term vanishes on dependent rows.

\subsection{Thirteen contributions in the last degree}

The quotient of $L_8$ by $K_8$ has dimension nineteen. We shall
use six planes for copies of the preceding test and seven lines
for scalar conditions. Numbering the positions of $\dd_8$ from
1 to 8, we write, for instance, $132547$ for the ordered pairs
$(1,3),(2,5),(4,7)$. Each listed pair carries $Z$, and we read
the remaining positions in increasing order. On the binary plane
let $H_*=\sum_{v\ne0}v^{\otimes3}$. The letters A--E in the next
two tables are local to this section.
\begin{center}
\begin{tabular}{@{}cllc@{}}
\toprule
Rule & Remaining positions & Prescribed output & Determinant factors\\
\midrule
A & None & Scalar 1 & 4\\
B & $u,u$ & Vector $u$ & 3\\
C & $v,u$ & Scalar $\delta(u,v)$ & 4\\
D & $H_*$ then $u$ & Vector $u$ & 3\\
E & $v,u,u,u$ & Scalar $\delta(u,v)$ & 3\\
\bottomrule
\end{tabular}
\end{center}
The number of factors includes those supplied by the remaining
positions. In rule D supply a determinant times $H_*$ using
\eqref{eq:cube}. Starting at the 11-dimensional $K_8$ the
prescribed contributions give the following successive dimensions.
\begin{center}
\begin{tabular}{@{}cll@{}}
\toprule
Rule & Pair strings in order & Dimensions in order\\
\midrule
A & $13254768$ & 12\\
B & $132547,\ 132548,\ 132647$ & 14, 16, 18\\
C & $132547,\ 132548,\ 132647,\ 132748$ & 19, 20, 21, 22\\
D & $1325,\ 1327,\ 1328$ & 24, 26, 28\\
E & $1325,\ 1327$ & 29, 30\\
\bottomrule
\end{tabular}
\end{center}

The independence we need is successive. Let $U$ be the space
before an entry and $T$ its output after applying $\dd_8$, with
the listed pairs normalized to $Z$. For A we adjoin $T$. For B
and D the inclusion $T(u)-u_XT(X)-u_YT(Y)\in U$ holds on the
four vectors, and we adjoin $T(X),T(Y)$. For C and E, with
arguments in order $(u,v)$, the corresponding inclusion is
$T(u,v)-\delta(u,v)T(X,Y)\in U$ on all sixteen pairs, and we
adjoin $T(X,Y)$. Both inclusions must hold in the original $U$,
before we adjoin the new vectors.

To compute these ranks one expands both orders at every pair,
the three cubes in D and the letters of each free vector. Starting
with the first letter of a string, each subsequent letter $a$
replaces the current polynomial $Q$ by $Qa+aQ$. Summing modulo
two and eliminating on 256-bit columns gives the stated inclusions
and ranks, as implemented in \texttt{check\_channels}.

We assign disjoint seven-variable blocks to the six vector entries,
in order B then D, and expand \eqref{eq:trace} term by term. In B put
the three determinants on the pairs and the column in both
remaining positions. In D put two determinants on pairs, the
third at $H_*$ and the column last. Each term has a bare
determinant pair, so when the prescribed vector is zero the whole
tensor vanishes by the rank test.

The seven scalar entries take 26 alternating forms in consecutive
sets of sizes $4,4,4,4,4,3,3$, in table order A, C, E.
Equation~\eqref{eq:boolean} and the same padding rule express
each scalar as a sum of products. The factors fill the listed
pairs in order. For C and E the last factor expands into input
determinants whose columns fill the remaining positions. When the
prescribed bit is zero, all forms in that set vanish, and a bare
pair receiving an entire zero form makes each padded monomial
zero in the tensor space.

In the product of the thirteen words in table order, consider
the last entry with nonzero prescribed output, if there is one.
All later entries vanish outright, and the preceding sum lies in
the old $U$. Independence prevents cancellation. We have proved
\begin{equation}\label{eq:eighttest}
 w_8=1\quad\Longleftrightarrow\quad
 \begin{gathered}
 \text{each of the six blocks has rank at most one}\\
 \text{and all 26 alternating forms vanish.}
 \end{gathered}
\end{equation}

\subsection{The 62-variable formula and its exact count}

The six blocks account for 42 variables. The remaining twenty
will enter only in minors with one column in a block. In the basis
of $F$ let $a_0,\ldots,a_5$ be the residues encoded by the
integers $0,\ldots,5$. Write $(x_i,y_i)\in F^2$ for the block
rows and $z,w'\in\Ft^{20}$ for the remaining rows. Define
\[
 V_i(b)=\pi_{20}(b,a_i b,a_i^2 b),
\]
where $\pi_{20}$ concatenates the three bit lists and drops the
last bit. Let $\Lambda$ consist of polynomials over $F$ of degree
at most three whose cubic coefficient uses just the first five
bits. In increasing degree then increasing bit order, use the 26
coordinate basis polynomials $\lambda$ to specify the forms
\[
 B_\lambda=\sum_{i=0}^5
  \bigl(\langle w',V_i(\lambda(a_i)x_i)\rangle+
        \langle z,V_i(\lambda(a_i)y_i)\rangle\bigr).
\]
These are alternating on the two binary rows. The coefficient
on the minor of bit $b$ in block $i$ and bit $d$ of the final
block is bit $d$ of $V_i(\lambda(a_i)\zeta^b)$. All other
coefficients are zero.

The indicator of the simultaneous zeros is
$2^{-26}\sum_{\lambda\in\Lambda}(-1)^{B_\lambda}$ by sign pairing.
Averaging over $z,w'$ requires
\[
 \sum_i V_i(\lambda(a_i)x_i)=\sum_i V_i(\lambda(a_i)y_i)=0.
\]
The zero polynomial allows all $382^6$ dependent block pairs.
For a nonzero polynomial vanishing at $j$ nodes the inactive blocks
have 382 choices each. At every other node absorb $\lambda(a_i)$
into both rows, preserving binary dependence.
The number $m_j$ of nonzero polynomials with a \emph{specified}
exact zero set of size $j$ satisfies
\begin{align*}
 m_j&=2^{26-7j}-1-\sum_{d=j+1}^3\binom{6-j}{d-j}m_d,\\
 (m_0,m_1,m_2,m_3)&=(64023946,504122,3971,31).
\end{align*}
Evaluation at up to three nodes is onto by interpolation using
polynomials of degree at most two. A nonzero polynomial here has
at most three roots, giving the descending recurrence.

As in Section~\ref{sec:count}, on active blocks sum the measures
on $(b,0),(0,b),(b,b)$ over $b\in F$ and subtract twice the point
mass at zero. For $c\in\{0,1,2,3\}^6$ let $s$ be its number of
zeros. For the three nonzero colours concatenate the corresponding
seven-column binary matrices
\[
 \binom{V_i}{0},\qquad \binom{0}{V_i},\qquad \binom{V_i}{V_i},
\]
and call the rank $\rho(c)$. A zero symbol can be an inactive
node or the subtracted point mass. Choosing the inactive subset
and counting the kernel of the concatenated matrix gives the
contribution of nonzero polynomials
\begin{align*}
 A_*&=\sum_c 2^{7(6-s)-\rho(c)}
 \sum_{j=0}^{\min(3,s)}\binom{s}{j}m_j\,382^j(-2)^{s-j}\\
 &=926102282241576 .
\end{align*}
The function \texttt{explicit\_forms} builds the coefficient
matrices and sums the $4^6$ ranks. By \eqref{eq:eighttest},
\[
 D_{w_8}(G_8)=2^{58-84-26}(382^6+A_*)
  =\frac{504172595461325}{562949953421312}<\frac9{10}.
\]

\subsection{Two alternatives and the scope of minimality}

There are two other ways to choose the alternating forms.
For the first we retain 62 variables and put $q=382/128^2$.
Among rank-two input matrices satisfying the six block conditions
we can make a single form vanish on at most half the matrices.
Indeed, at least one minor is nonzero on each matrix, so averaging
over coefficient lists gives exactly half. At each of 26 steps
we choose the lexicographically first list on the ordered minors
for which at most half the surviving matrices give zero. Only
those zeros enter the next step.
The rank-one mass bound \eqref{eq:mass} gives the upper estimate
\[
 2^{58}\bigl(2^{-26}q^6+3\cdot2^{-62}\bigr)
   =\frac{61745365805953}{70368744177664}<\frac9{10}.
\]

The second choice uses 29 fresh columns, with rows $x,y$ over
the field of order $A=2^{29}$ in the basis specified in
Section~\ref{sec:norms}. The alternating forms are the first
26 coordinates of $xy^2+x^2y$. Before projection the zeros
are the $3A-2$ dependent pairs. Scaling both rows scales the
value by the cube, which permutes nonzero elements since
$\gcd(3,A-1)=1$. Each nonzero fibre therefore has size $A-2$.
Seven nonzero values lie in the projection kernel, giving for
71 inputs the exact ratio
\[
 2^{58}q^6\frac{3A-2+7(A-2)}{A^2}
 =\frac{16291088156268232676479}{18889465931478580854784}
 <\frac9{10}.
\]

How much of the arity is forced by \eqref{eq:eighttest}?
For arbitrary alternating forms, consider a first row with
$j$ nonzero seven-bit blocks. These give $6j$
independent linear conditions on the second row, followed by at
most 26 more. When the first row is nonzero the kernel contains
it, so has dimension at least $a_j=\max(1,k-6j-26)$. For the
zero row all second rows work. Thus
\[
 D\ge 2^{58-2k}\left(2^{k-42}\sum_{j=0}^6
          \binom6j127^j2^{a_j}+2^k-2^{a_0}\right).
\]
At $k=60$ the right side is $11939315307217/8796093022208>1$.
Smaller $k$ are excluded by \eqref{eq:mass}.

If every minor joins the 42 block columns to a remaining column,
each combination of the forms has shape
$\langle w',Lx\rangle+\langle z,Ly\rangle$ for a binary
$(k-42)\times42$ matrix $L$ on the two block rows $x,y$.
Averaging its sign over the remaining rows counts block pairs
with $Lx=Ly=0$. For $k\le61$ the kernel dimension is at least
$84-k$, giving at least $3\cdot2^{84-k}-2$ dependent pairs.
The zero combination contributes $382^6$, so
\[
 D\ge\frac{382^6+(2^{26}-1)(3\cdot2^{84-k}-2)}{2^{52}}
 \ge\frac{2398064091164705}{2251799813685248}>1 .
\]
Hence 62 is minimal under this restriction. The case of 61 inputs
with unrestricted alternating forms is undecided by this argument.

\section{Alternating pairs at odd primes}\label{sec:patterns}

In the binary example we found the required placements of
alternating pairs by direct calculation. At odd primes we need
many more placements, and a filtration lets us count them all
at once. Throughout this section $p$ is odd and $p\nmid n$.
Over $\Fp$ let $T_{i,b}$ be the degree-$i$ string space of weight $b$,
where the weight counts letters $Y$. In $V^{\otimes n}$ define
$\mathcal F_r$ to be spanned by tensors with $r$ disjoint ordered
pairs of positions occupied by $Z$ and all other positions free.
These spaces form a decreasing filtration. Interchanging two
free positions changes a tensor by an element of the next term,
so the free positions behave like commuting variables in the
quotient. The projection $\dd_n/n$ is a linear combination of
permutations of positions and therefore preserves each space
and each weight.

\begin{lemma}\label{lem:patterns}
Let $0\le r\le\lfloor n/2\rfloor$. At $r=\lfloor n/2\rfloor$
the next term is the empty span $\mathcal F_{r+1}=0$.
In $\mathcal F_r/\mathcal F_{r+1}$ the image of $\dd_n/n$ has
\begin{equation}\label{eq:copies}
 q_r=\ww(n-r,r)-\ww(n-r+1,r-1)
\end{equation}
independent copies of the commutative homogeneous polynomials
of degree $s=n-2r$ in $X,Y$. One may use the same $q_r$ pair
patterns at all weights $r,\ldots,n-r$. Within each pattern
the free positions contribute their commutative product.
\end{lemma}

\begin{proof}
We first count patterns before applying the projection. At weight
$r$ consider the strings with $r$ letters $Y$ in which no prefix
has more $Y$ than $X$. Matching each $Y$ to the last unmatched
preceding $X$ and alternating each matched pair gives a tensor
whose least string for $X<Y$ is the original
one. Thus we have $\binom nr-\binom n{r-1}$ independent tensors,
using $\binom n{-1}=0$. The count follows by exchanging letters
through the first excess $Y$ in each bad string, with inverse
cut at the first excess $X$.

For $r\le b\le n-r$ change $b-r$ free letters to $Y$. The
coefficient of $z^{b-r}$ under $Y\mapsto Y+zX$ recovers the
weight-$r$ tensor, since this substitution fixes $Z$. That
coefficient vanishes on $\mathcal F_{r+1}$ at weight $b$ because
at least $r+1$ letters $Y$ must remain. Hence the same lower
bound holds at each allowed weight in the quotient. For fixed
$b$ the bounds telescope over $0\le r\le\min(b,n-b)$ to
$\binom nb$, the whole dimension. They are equalities, and the
coefficient maps are isomorphisms to weight $r$ on the indicated
quotients. Interchanging free positions changes a tensor by an
element of $\mathcal F_{r+1}$, proving the product rule.

The coefficient maps commute with $\dd_n/n$. For a projection
preserving a filtration, its image on a filtered space equals
the intersection of that space with the full image, since every
element of the intersection is its own projection. Thus on the
image each successive quotient still has constant dimension over
its allowed weights. Subtract the total image dimensions at
weights $r$ and $r-1$, using Lemma~\ref{lem:primitive}, to get
\eqref{eq:copies}. Choose independent patterns at weight $r$
after applying $\dd_n$ with all free letters $X$. The coefficient
maps prove independence for the same patterns at every allowed
weight.
\end{proof}

To fix the choice of patterns we write the smaller position of
each pair first, sort pairs by first position and scan the
patterns lexicographically, retaining each increase in rank at
weight $r$. At each weight we lift the basis by putting all free
$X$ before all free $Y$ and applying $\dd_n$. Together these
lifts form a basis of $L_n$ by the successive quotients. A
\emph{copy} will mean one selected pattern with these lifts,
indexed in order of selection.

\section{The odd-prime groups}\label{sec:oddgroups}

We first ask what the patterns of Section~\ref{sec:patterns} give
when the entire word lies in degree $n$. This separates the choice
of the group from the problem of controlling higher terms. The
same construction of words will be useful again in class ten.

\begin{proposition}[Words confined to the last degree]\label{prop:last}
At each odd prime there is also a two-generator group of order
$p^m$ and class $n$ with $D<3/5$ for each of two words made of
length-$n$ commutators. Their arities are $k=m+2$ by finite
selection and the indicated arity by direct formula. The first
is minimal for strict deficit among laws on every proper subgroup
of this group.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & $n$ & $m$ & $k$ & Direct formula\\
\midrule
3 & 14 & 1120 & 1122 & 2462\\
5 & 14 & 778 & 780 & 1756\\
7 & 16 & 1461 & 1463 & 2948\\
11 & 18 & 5164 & 5166 & 10648\\
13 & 18 & 5161 & 5163 & 10624\\
17 & 18 & 5156 & 5158 & 10584\\
$\ge19$ & 17 & 3419 & 3421 & 7582\\
\bottomrule
\end{tabular}
\end{center}
\end{proposition}

For $p=3,5,7,11,13,17$ we truncate at the degree $n$ of the
proposition and factor out the two-sided ideal spanned by strings with
more than $R$ letters $Y$. The logarithm to base $p$ of the order
below degree $n$ is
\begin{equation}\label{eq:cost}
 M=\sum_{\substack{1\le a+b<n\\ b\le R}}d_p(a,b).
\end{equation}
Indeed, lift a bihomogeneous basis of primitives in each degree
as in Lemma~\ref{lem:primitive}. A lift of bidegree $(a,b)$ has
in each term after subtracting one at least $a$ letters $X$ and
$b$ letters $Y$, by the commutator formula, multiplication and
powers. Products of the lifts in increasing degree and fixed
basis order, to exponents in $\{0,\ldots,p-1\}$, give unique
normal forms by successive leading components. Lifts with $b>R$
disappear and all remaining leading components are independent.
This proves \eqref{eq:cost} and the corresponding assertion in
the last degree.

It remains to specify which coordinates survive in the last
degree. A triple $(r,j,l)$ retains the coefficient of
$X^{s-j}Y^j$ in the $s=n-2r$ free positions of each of the first
$l$ copies at level $r$. Its total weight is $h=r+j\le R$.
All triples at a common $r$ use the same ordered copies. The span
of the other degree-$n$ basis vectors gives the central subgroup
by which we quotient, under the identification $a\mapsto1+a$.
For the last row we need one further quotient, described below.
\begin{center}
\small
\begin{tabular}{@{}rrrrl@{}}
\toprule
$p$ & $n$ & $R$ & $M$ & Retained triples $(r,j,l)$\\
\midrule
3 &14&6&866 & $(3,2,20),(5,1,73),(4,0,44),(5,0,73)$\\
  &  & &    & $(3,1,20),(3,0,20),(2,1,4)$\\
5 &14&5&579 & $(4,1,44),(4,0,44),(5,0,73),(3,0,20)$\\
  &  & &    & $(2,1,5),(2,0,5),(3,1,8)$\\
7 &16&5&1152 & $(4,1,77),(5,0,161),(4,0,71)$\\
11&18&6&4185 & $(6,0,550),(5,0,308),(4,0,121)$\\
13&18&6&4185 & $(6,0,550),(5,0,308),(4,0,118)$\\
17&18&6&4185 & $(6,0,550),(5,0,308),(4,0,113)$\\
$\ge19$&17&6&2702 & $(6,0,364),(5,0,224),(4,0,100),(3,0,29)$\\
\bottomrule
\end{tabular}
\end{center}
For example, at $n=14$ the available counts $q_2,q_3,q_4,q_5$
are $5,20,44,73$. At $n=16$ the counts $q_4,q_5$ are $77,161$.
At $n=18$ the counts $q_4,q_5,q_6$ are $123,308,550$, and at
$n=17$ the counts $q_3,\ldots,q_6$ are $32,100,224,364$.
Thus each $l$ is at most the number of available copies, and in
each row
\[
 m=M+\sum_{(r,j,l)}l.
\]
The last degree is spanned by ordinary length-$n$ brackets and
has a nonzero surviving coordinate. This gives exact class $n$.
The two independent first components give the generator rank.

\subsection{Reducing the lower degrees for primes at least nineteen}

For the last row we can reduce the lower layers further without
losing the selected coordinates. Here $n=17<p$.
Let $E,F$ be the derivations given by $EX=Y$, $EY=0$, $FY=X$,
$FX=0$. They preserve Lie spaces. Checking the letters and using
the derivation rule gives $FE-EF=(i-2b)\id$ on $T_{i,b}$.

\begin{lemma}\label{lem:strings}
Let $W$ be $V^{\otimes i}$ or $L_i$ for $i\le17$, with weight
spaces $W_b$ taken as zero outside $0\le b\le i$. For $d\ge0$
the rank of $E^d:W_{b-d}\to W_b$ is the smaller dimension.
If $b\le i/2$, then $W_b=EW_{b-1}\oplus(\ker F\cap W_b)$.
\end{lemma}
\begin{proof}
For $u\in W_a$ killed by $F$, induction gives
\[
 FE^k u=k(i-2a-k+1)E^{k-1}u.
\]
Starting at weight zero, we construct a basis in strings
$u,Eu,\ldots$. At each new weight $b\le i/2$ we extend the
preceding strings once. Since $p>i$, the nonzero factors in
the formula make $F$ map the extensions bijectively to the
preceding basis. A basis of the kernel completes this one.
Above the middle we continue each string
starting at $a$ through weight $i-a$. At weight $b>i/2$,
applying $F^{2b-i}$ sends these vectors to nonzero multiples of
the basis at $i-b$. Symmetry under exchange of letters gives
the dimension. Thus these are bases too, and $F$ is injective
above the middle. One further $E$ at a string end is killed by
$F$ there and hence zero. The occupied intervals $[a,i-a]$ are
nested, so the number of strings meeting both weights is the
smaller dimension.
\end{proof}

The homogeneous ideal we use in the truncated tensor algebra
has degree-$i$ part
\begin{equation}\label{eq:ideal}
 \sum_{b>6}T_{i,b}+ E^{18-i}V^{\otimes i},\qquad 1\le i\le17 .
\end{equation}
For a letter $v$ the identity
$(E^d a)v=E^d(av)-dE^{d-1}(aEv)$ follows from $E^2v=0$.
The analogous identity holds on the left. In the next degree
the required power falls by one, proving the ideal property.
The projection $\dd_i/i$ commutes with $E$ and preserves weights.
Applying it shows that the intersection of \eqref{eq:ideal} with
$L_i$ is given by the same rule inside $L_i$.

Before passing to this quotient we work with the generators
$\exp X,\exp Y$ in the degree-17 truncation. All denominators in
the exponential and logarithm series through degree 17 are
invertible. Their inverse
identities and the logarithm rule for commuting products follow
from the one-variable series and the binomial formula in degrees
less than $p$. Under the ordinary coproduct with total-degree
truncation each generator goes to its tensor square, since the
two placements commute. This holds for every group element $g$,
so $\log g$ is primitive in every degree. Conversely all ordinary
leading brackets occur by the first components. The group thus
has at least $p^{\sum_i\dim L_i}$ elements, and its logarithms lie
in a space of this size by Lemma~\ref{lem:primitive}. Hence its
logarithms fill $\bigoplus_i L_i$. Both series commute with
algebra quotients, so Lemma~\ref{lem:strings} gives the exact cost
\begin{equation}\label{eq:largecost}
 M=\sum_{i=1}^{16}\sum_{b=0}^{\min(6,i)}
 \max\{0,\ww(i-b,b)-\ww(i-b+d,b-d)\}=2702,\qquad d=18-i.
\end{equation}

At degree 17 and weight $r\le6$ we quotient by
$E(L_{17})_{r-1}$, using weight subscripts. The level-$r$
all-free-$X$ patterns are killed by $F$ since $FZ=0$.
By Lemma~\ref{lem:strings} and \eqref{eq:copies} they give a
basis modulo $E$ at this weight. Retain the first copies specified
in the last row and kill the other directions. Here $j=0$
throughout. A level-$r$ tensor has no weight below $r$ and its
weight-$r$ part uses precisely the all-$X$ coefficient in the free
positions.

\section{The odd-prime words}\label{sec:norms}

Each surviving coordinate should impose several equations at
once. The norm of a finite field extension lets us replace
simultaneous vanishing by a single scalar equation. For $a>0$
let $N_a$ be the determinant of multiplication by an element of
$\mathbb F_{p^a}$, written in its $a$ base-field coordinates.
It is homogeneous of degree $a$ and vanishes exactly on the
zero vector. We set $N_0=1$.

To specify the coordinates we recall the elementary construction.
A splitting field of $T^{p^a}-T$ is obtained by successive
adjunction of roots of irreducible factors, using
Euclidean division to obtain fields. Its derivative is $-1$.
The $p^a$ distinct roots form a field by Frobenius and inversion,
of dimension $a$ over $\Fp$. Each proper subfield has degree
$d\le a/2$ by multiplication of dimensions and consists of roots
of $T^{p^d}-T$, since each unit permutes its nonzero elements by
multiplication. As $\sum_{d=1}^{\lfloor a/2\rfloor}p^d<p^a$,
an element of degree $a$ exists. For $a>1$ choose the first monic
irreducible polynomial of degree $a$ in lexicographic order of
coefficients starting with the constant term, and take increasing
powers of its root. In degree one use the base field. The field
in \eqref{eq:trace} has its own specified polynomial.

\subsection{Producing a single coordinate}

For each retained coordinate in Section~\ref{sec:oddgroups} put
\[
 s=n-2r,\qquad h=r+j,\qquad t=s-(p+1)j .
\]
Every entry satisfies $t\ge0$ and either $t=0$ or $h+t>R$.
The reason for the latter condition will appear when we consider
a vanishing second norm. For now let $b_1,\ldots,b_h$ be $h$
alternating forms on the two input rows, each a linear combination
of minors, and let $u_1,\ldots,u_t$ be $t$ linear combinations
of input columns. We shall give two choices below. The scalar
we want in this coordinate is
\begin{equation}\label{eq:test}
 N_h(b_1,\ldots,b_h)\,N_t((u_1)_X,\ldots,(u_t)_X).
\end{equation}

In each monomial of the expanded norms we order the factors by
increasing index, with repetitions. The first $r$ factors of
the first norm occupy the bare determinant pairs of the chosen
pattern. Each of the other $j$ factors uses a successive group
of $p+1$ free positions, taken in increasing order. A determinant
of columns $a,b$ in such a factor contributes the tensor
\begin{equation}\label{eq:frobenius}
 a^{\otimes p}\otimes b-b^{\otimes p}\otimes a ,
\end{equation}
with the insertion extended linearly over the list of determinants.
In the commutative product this gives $\delta(a,b)(X^pY-XY^p)$
by Frobenius over $\Fp$. Even before commuting the positions the
pure $X$ term cancels, so every surviving string has at least
one $Y$ in this group of positions. The last $t$ positions carry
the columns in the monomial of the second norm. All polynomial
coefficients enter the word as in Section~\ref{sec:common}.

By Lemma~\ref{lem:patterns} the polynomial at level $r$ in the
selected copy is exactly
\[
 N_h(b_1,\ldots,b_h)(X^pY-XY^p)^j N_t(u_1,\ldots,u_t),
\]
where each $u_i$ now denotes its linear polynomial in $X,Y$.
The coefficient at free $Y$ exponent $j$ is \eqref{eq:test},
and no lower free exponent occurs. Membership in $\mathcal F_r$
precludes earlier levels. At this level no other copy is affected.
For $p\ge19$ the weight-$r$ statement at the end of
Section~\ref{sec:oddgroups} gives the same conclusion.

If the first norm in \eqref{eq:test} is zero, every $b_i$ vanishes.
Each monomial then vanishes in the tensor space because $r\ge1$
and at least one bare pair receives a whole zero form.
If the second norm vanishes then $t>0$ and every $u_i$ is a
multiple of $Y$. Every surviving term has at least $r+j+t=h+t>R$
letters $Y$ and dies in the quotient. Thus a zero prescribed
coefficient makes the entire coordinate word trivial. In the
product of these words in increasing order of
$(r,j,\text{copy index})$, later terms cannot cancel the first
nonzero prescribed coefficient. Hence the word is $1$ exactly
when all tests
\eqref{eq:test} vanish, including when different triples use the
same copy.

\subsection{Finite selection on \texorpdfstring{$m+2$}{m+2} columns}

We now bound the number of rank-two solutions with $k=m+2$.
On any fixed rank-two input matrix a uniform alternating form
has uniform value in $\Fp$ since some minor is nonzero.
A uniform column combination has uniform first coefficient
since the first row is nonzero. Independent choices give zero in
\eqref{eq:test} with probability
\[
 P(h,t)=
 \begin{cases}
  p^{-h},&t=0,\\
  p^{-h}+p^{-t}-p^{-h-t},&t>0 .
 \end{cases}
\]
Averaging over coefficient lists, we see that for \emph{any}
set of rank-two matrices some list leaves at most the fraction
$P(h,t)$ of them as zeros. Starting with all rank-two matrices,
we apply this observation to the surviving zeros at each
coordinate in the stated order. We always choose the first such
list, even if no matrices remain. We order the lists
lexicographically on residues $0,\ldots,p-1$, recording the $h$ forms
by increasing column pairs and then the $t$ combinations by
increasing column. The choice depends only on $p$ and the table
and is made before evaluation.

By \eqref{eq:mass} the resulting deterministic word satisfies
\begin{equation}\label{eq:odd}
 D_{\widetilde w_p}(G)\le \frac{p+1}{p^2}+p^m\prod_{(r,j,l)}P(h,t)^l
 <\frac35 .
\end{equation}
The arithmetic of the strict comparison is given below. Every
test has at least one bare determinant pair. Hence the word is
a law on all proper subgroups, and Section~\ref{sec:mass} proves
conditional minimality of $k=m+2$ for strict deficit.

\subsection{Direct formulas on disjoint columns}

At the cost of more variables we can give the coefficients
directly. For each coordinate we use $2h$ fresh variables and
read the rows as $(A,B),(C,D)$ over $\mathbb F_{p^h}$, each
component using $h$ consecutive columns in the fixed basis. The
$h$ coordinates of $AD-BC$ are alternating bilinear forms in
the two rows with coefficients given by products of basis
elements. When $t>0$ we use the first
$\min(t,2h)$ columns for the linear combinations, repeating the
first column to pad if necessary. Put $d_*=\min(t,2h)$ for $t>0$
and $d_*=2h$ otherwise.

If the first $d_*$ entries of the first row vanish, the second
norm vanishes or the whole first row is zero. Otherwise the
first row over the extension field is nonzero and the determinant
is uniform by linearity in the second row. Independence of the
blocks gives the exact formula
\begin{equation}\label{eq:direct}
 D_{\mathrm{direct}}=p^m\prod_{(r,j,l)}
 (p^{-d_*}+p^{-h}-p^{-d_*-h})^l<\frac35,
 \qquad k_{\mathrm{direct}}=2\sum_{(r,j,l)}lh .
\end{equation}

\subsection{Rational comparisons}\label{sec:comparison}

Let $a=h$ for $t=0$, $a=\min(h,t)$ otherwise, and $e=\sum la-m$.
For both formulas $\min(h,d_*)=a$. Dropping a negative summand
in the two probabilities gives respective upper bounds
\begin{align*}
 U&=\frac{p+1}{p^2}+p^{-e}\prod_{t>0}(1+p^{-|h-t|})^l,\\
 U_*&=p^{-e}\prod_{(r,j,l)}(1+p^{-|h-d_*|})^l .
\end{align*}
The last two columns give strict integer upper bounds for the
two expressions after multiplication by 1000.
\begin{center}
\begin{tabular}{@{}rrrrr@{}}
\toprule
$p$ & $e$ & $2\sum lh$ & $1000U$ below & $1000U_*$ below\\
\midrule
3&38&2462&578&304\\
5&11&1756&478&342\\
7&13&2948&187&24\\
11&160&10648&210&112\\
13&151&10624&86&3\\
17&136&10584&81&18\\
19&8&7582&70&15\\
\bottomrule
\end{tabular}
\end{center}
Each comparison is obtained by substituting the triples and
clearing powers of $p$. In the last row all $j=0$, hence the
parameters are fixed for $p\ge19$, and the displayed bounds
decrease with $p$. This proves \eqref{eq:odd} and \eqref{eq:direct}
for the full range and completes the proof of
Proposition~\ref{prop:last}.

\section{Three degrees suffice at every odd prime}\label{sec:ten}

We now use degrees eight, nine and ten together. The advantage is
that the earlier degrees already contribute to the group order.
To use them for tests we need a zero in degree eight to persist
for two more degrees. We achieve this by averaging over inversions
in individual commutator positions. The argument also works at
$p=3$, where dividing by the length of a nine-fold bracket would
be impossible.

\subsection{Keeping only three occurrences of \texorpdfstring{$Y$}{Y}}

We begin with the group of Section~\ref{sec:common} for $n=10$
and discard strings of weight greater than three, as in
\eqref{eq:cost}. To find enough independent tests in the remaining
weights we need a substitute for the projection of
Lemma~\ref{lem:patterns} in degrees divisible by $p$.

Write $W_{i,b}$ for the part of $L_i$ of weight $b$. Let
$\partial$ be the derivation sending $Y$ to $X$ and $X$ to zero
in the original tensor algebra, before the weight cutoff. We
shall use the following facts for $5\le i\le10$.
\begin{lemma}\label{lem:threeweights}
For $1\le b\le3$ we have $\dim W_{i,b}=\ww(i-b,b)$.
For $b=2,3$ the map
$\partial:W_{i,b}\to W_{i,b-1}$ is onto.
For $8\le i\le10$ its kernel is spanned by images under $\dd_i$
of patterns with $b$ disjoint alternating pairs and all other
positions filled by $X$.
\end{lemma}
\begin{proof}
We first compare ordinary and restricted Lie expressions.
Every bracket of restricted Lie expressions belongs to the
ordinary Lie space. Indeed, bracketing with a $p$th power is
iterated bracketing, by the binomial theorem for left and right
multiplication.
Induction on expressions first gives that the ordinary Lie space
is stable under all these adjoint actions, and then reduces a
bracket of two powers to ordinary brackets. Thus in the construction
of Lemma~\ref{lem:primitive} only a final $p$th power can add to
the ordinary space. Here this requires $p=3$, $b=3$ and $i=6$
or $9$. The roots have bidegree $(1,1)$ or $(2,1)$ respectively,
both one-dimensional, so the cubes add at most one dimension
in each case. The dimension formula and upper bound in that
lemma give equality throughout.

The strings $[Z,\ldots]$ span by left nesting. Index the tail by
its subset of $Y$ positions. On formal singletons $\partial$ gives
the empty set, and on pairs it gives $e_{\{a,b\}}\mapsto e_a+e_b$.
These maps are onto since there are at least three positions and
$2$ is invertible. Their kernels are spanned respectively by
differences and by
\[
 e_{\{a,c\}}-e_{\{a,d\}}-e_{\{b,c\}}+e_{\{b,d\}}
 \qquad(a,b,c,d\ \text{distinct}).
\]
Indeed, modulo the displayed relations every pair avoiding a fixed
position $1$ is a combination of $e_{\{2,3\}}$ and pairs meeting
$1$, by changing one endpoint at a time. These give just as many
generators as there are positions.

Surjectivity passes to brackets. Every indicated pattern lies in
the kernel. For $p\nmid i$ Lemma~\ref{lem:patterns} supplies the
required number by dimension subtraction. Suppose $p\mid i$.
For weight two the assertion follows from the singleton calculation
since $[Z,X,\ldots,X]\ne0$. For weight three represent a kernel
element by a formal sum of pairs. Its image under $\partial$ is
a formal singleton sum $v$ representing zero, with coefficient sum
zero by one further application of $\partial$. Changing one $X$ to
$Y$ in all possible ways defines the opposite derivation $E$, which
also kills $Z$. Thus $Ev$ is a relation on pairs,
and $\partial Ev=(i-4)v$ by counting the changes on $i-2$ tail
positions. Subtracting $Ev/(i-4)$ from the representative, valid
since $p$ is odd and divides $i$, gives a formal kernel element.
The double differences above now give the desired patterns.
\end{proof}

The dimensions given by the lemma determine how many relations
we can impose without losing the kernel of $\partial$.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$i$ & 5&6&7&8&9&10\\
\midrule
$\dim W_{i,2}$ &2&2&3&3&4&4\\
$\dim W_{i,3}$ &2&3&5&7&9&12\\
\bottomrule
\end{tabular}
\end{center}
For $5\le i\le10$ choose $S_i\subset W_{i,3}$ mapping isomorphically
onto $W_{i,2}$ under $\partial$, with $[S_i,X]\subseteq S_{i+1}$
for $i<10$. Indeed right bracketing with $X$ commutes with $\partial$
and is injective on positive weights in the untruncated algebra.
A homogeneous polynomial commuting with $X$ must have all strings
beginning with $X$, and cancelling that letter repeatedly leaves
only a power of $X$. Thus at each step we can extend the preceding
brackets to the required basis, taking left brackets in lexicographic
order whenever their images increase rank.

Each newly chosen bracket lifts to a group commutator, which we
extend by repeated right commutators with $1+X$ through degree
ten. We quotient by the subgroup generated by these lifts.
Each has at least three $Y$'s in every nonconstant term, so they commute,
have exponent
dividing $p$ and commute with $1+Y$. Their span is normal by the
construction with $1+X$ and finiteness. Independence of the leading
terms in each degree precludes further relations. This removes
$2+2+3+3+4=14$ dimensions below degree ten. At $p=3$ also kill
$(1+X)^9=1+X^9$, whose only possible further commutator is in
degree ten of weight one.

In degrees $8,9,10$ we choose pattern bases for the kernels in
Lemma~\ref{lem:threeweights} by successive rank increases as in
Section~\ref{sec:patterns}. The following table specifies how
many initial basis vectors we use for tests in each row. Here
$r$ is the number of pairs and $t=i-2r$ is the number of free
positions.
\begin{center}
\begin{tabular}{@{}rrrrl@{}}
\toprule
$i$ & $r$ & $t$ & Number & Type\\
\midrule
8 &3&2&4& Product of norms\\
9 &2&5&3& Product of norms\\
9 &3&3&5& Norm of three cubic forms\\
10&2&6&$u$& Product of norms\\
10&3&4&$v$& Product of norms\\
\bottomrule
\end{tabular}
\end{center}
In degree ten only the $u+v$ indicated basis directions are to
survive. We extend the two full kernel bases by $S_{10}$ in
weight three and by a complement in weight two, then kill all
unselected basis vectors and all other weights. This includes
every degree-ten relation specified above. The
chosen weight-three directions in each earlier degree are also
independent modulo $S_i$, by injectivity of $\partial$ there.
The order calculation uses \eqref{eq:cost} with $R=3$, $n=10$.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$p$ & $M$ & $u$ & $v$ & $m=M-14-\one_{p=3}+u+v$ & $m+2$\\
\midrule
3 &58&3&8&54&56\\
5, 7 &54&1&6&47&49\\
$\ge11$ &53&1&5&45&47\\
\bottomrule
\end{tabular}
\end{center}
The resulting two-generator group has class ten because some
length-ten bracket survives. All basis choices left open here can
be made by first rank increase on the ordered strings or brackets
as appropriate.

\subsection{Preventing higher terms from surviving}\label{sec:survive}

It is easy to prescribe the first component of a test. The
difficulty is to control what remains when that component
vanishes. For the products of norms we use \eqref{eq:test} with
$h=r$ and the indicated $t$, placing the $r$ alternating factors
on the bare pairs. The cubic tests have the form
\[
 N_3(f_1,f_2,f_3),\qquad
 f_j=\sum_{a<b,c}\lambda_{j,abc}\delta(v_a,v_b)(v_c)_X ,
\]
where the sum ranges over $a<b$ and arbitrary $c$. In each
monomial of the norm, one cubic factor occupies each pair and
its corresponding free position, in order. We alternate the
pair and place the whole column in the free position. In either
test the component in degree $i$ has no weight below $r$, and at
weight $r$ it is the chosen basis vector times the prescribed
scalar. This follows just by taking $X$ in every free position.

To control the higher terms we average over inversions after
expanding in input labels, including the linear combinations in
free positions. We replace each left commutator
$C(g_1,\ldots,g_i)$ by the product of
\begin{equation}\label{eq:signs}
 C(g_1^{\epsilon_1},\ldots,g_i^{\epsilon_i})^{
       2^{-i}\prod_j\epsilon_j}
 \qquad(\epsilon_j\in\{-1,1\}),
\end{equation}
over all sign lists in lexicographic order, reading exponents
modulo $p$. In $1+J_8$ multiplication adds the nonconstant
terms, so this product is a signed average. In the leading term
each sign occurs once in the bracket and once in the exponent,
leaving that term unchanged. It is essential here that the signs
belong to positions independently, even for repeated labels.

\begin{lemma}\label{lem:persist}
A zero prescribed scalar makes its word trivial already in the
weight-cutoff group, before imposing the lifted relations.
\end{lemma}
\begin{proof}
The point is that there are at most two degrees to spare.
In the noncommutative expansion of
$C(1+z_1,\ldots,1+z_i)-1$ every monomial uses every slot, since
setting any $z_j=0$ gives zero. After substituting
$z_j=g_j^{\epsilon_j}-1$ we assign to each slot the total degree
of all its occurrences. There are at most $10-i$ degrees in
excess of one per slot. At a fixed monomial and degree
assignment the sums in disjoint pairs and free slots can be taken
independently, with the resulting tensors placed back in the
specified order. A pair with no excess thus supplies its alternating
form times $Z$, in its two positions.

If $N_r$ vanishes in a product test, all its forms vanish, and
$r>10-i$ leaves a pair with no excess. If the cubic test vanishes,
each of its three cubic forms vanishes. At most one of the three
groups of slots has excess. In each untouched group the determinant
contributes one $Y$ and the free position has zero $X$ coefficient
after summation. Thus at least four $Y$'s occur.

Suppose instead that $N_t$ vanishes. Every untouched free slot
now supplies a multiple of $Y$. The $r+t$ pairs and free slots
together therefore supply at least $r+t-(10-i)$ letters $Y$,
which suffices except at $i=8$. There $r+t=5$, so we must
account for a possible loss of two letters. This is where the
signed average is needed. Even a pair or free slot with one
degree of excess still supplies a $Y$. Indeed, two occurrences of
one slot in degree two cancel in \eqref{eq:signs}, since their
sign dependence is even. For a
single occurrence in degree two the averaged component is that of
$(g-g^{-1})/2$. Setting $Y=0$ sends $g$ to $(1+X)^a$ for some
integer $a$, so its averaged pure $X^2$ coefficient is
\[
 \tfrac12\left(\binom a2-\binom{-a}2\right)=-a/2 .
\]
This is a fixed multiple of the first coordinate. Hence the pure
$X$ contribution still cancels in an alternating pair or a free
combination with zero first coordinate. At most one pair or free
slot can have two degrees of excess, leaving at least four $Y$'s
in every case.
\end{proof}

Now form the product of the tests in table order. If any scalar
is nonzero, consider the first row containing such a scalar.
Lemma~\ref{lem:persist} removes all earlier words. In the degree
and weight of this row the selected vectors are independent,
and later rows have higher degree or higher minimum weight in
the same degree. The relations preserve this independence by
the preceding construction. Thus the identity fibre is exactly
the common zero set on projected inputs.

\subsection{Counting the zeros}

For finite selection we again take $k=m+2$ and proceed as in
Section~\ref{sec:norms}. Only the cubic test needs a new count.
We choose its coefficients independently before applying the
same averaging rule, ordering indices lexicographically. At
rank two some minor and some first coordinate are nonzero.
Since the index $c$ is unrestricted, the three forms have
independent uniform values. The zero fraction in the averaging
step is therefore $p^{-3}$ for a cubic test and $P(r,t)$ for a
product test.

For the direct word we use disjoint blocks as in
\eqref{eq:direct}, with nine columns for each cubic test. We
read their rows as $U,V_0\in K^3$ for $K=\mathbb F_{p^3}$.
Let $T$ be multiplication
by a generator of a cubic extension of $K$ in its power basis,
chosen by the same irreducibility rule as in Section~\ref{sec:norms}
with elements of $K$ ordered by their coordinates. Take the three
base-field coordinates of
\[
 \det(U,V_0,TU)
\]
as $f_1,f_2,f_3$. Expanding in the first two columns gives
sums of minors of the two input rows over $\Fp$ times first-row
entries, by bilinearity and alternation. For $U\ne0$, $TU$ is
independent of $U$ over $K$, so this determinant is uniform in $K$
as $V_0$ varies. The zero probability is
$p^{-9}+p^{-3}-p^{-12}$.

Write $B(a,b)=p^{-a}+p^{-b}-p^{-a-b}$. An upper bound $U_0$ for
finite selection and the exact direct value $D_0$ are therefore
\begin{align*}
 U_0&=\frac{p+1}{p^2}+
 p^{m-15}B(3,2)^4 B(2,5)^3 B(2,6)^u B(3,4)^v,\\
 D_0&=p^m B(3,2)^4 B(2,4)^{3+u}B(3,9)^5 B(3,4)^v .
\end{align*}
The direct arity is $4\cdot6+3\cdot4+5\cdot9+4u+6v$.
Clearing denominators gives the strict upper bounds below.
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
$p$ & $1000U_0$ below & $1000D_0$ below\\
\midrule
3&568&191\\
5&486&279\\
7&241&83\\
11&298&205\\
\bottomrule
\end{tabular}
\end{center}
For $p\ge11$, after extracting $p^{-\min(a,b)}$ from $B(a,b)$,
the remaining factor is $1+p^{-|a-b|}-p^{-\max(a,b)}$.
All pairs here have $a\ne b$, and these factors decrease for
$p\ge11$ by differentiation. The net power in both products
including normalization is $p^{-1}$ in this range. Thus both
comparisons hold for every odd prime. All tests vanish at rank
at most one, so Section~\ref{sec:mass} proves the asserted
minimality. This completes the proof of Theorem~\ref{thm:all}.

\section{Positive results in arbitrary arity}\label{sec:small}

For the lower bounds we look for sets of inputs on which the
word becomes a homomorphism or a quadratic map. We normalize
the exponent sums as in Section~\ref{sec:arity}.

\subsection{Class two and abelian factors}

Suppose first that $G$ has class at most two. If we restrict
the first input to the central subgroup $A=G'$, collecting
the remaining letters by adjacent interchanges leaves
\[
 x_1^d\prod_{2\le i<j\le k}[x_i,x_j]^{a_{ij}}.
\]
Central commutators are multiplicative in each argument. The
integer alternating coefficient matrix can be reduced by
simultaneous basis changes to disjoint two-by-two blocks.
Indeed among nonzero entries attainable by such changes choose
one of least positive absolute value, move it to the first pair
and adjust its sign. It divides each entry meeting that pair,
since addition of a multiple of a basis vector would otherwise
give a smaller nonzero remainder. Clear these entries and repeat
on the remaining matrix. The basis operations are implemented
by the tuple bijections of Section~\ref{sec:arity}, using
bilinearity modulo the centre. Fixing one letter per pair now
gives a homomorphism from the product of $A$ and the remaining
copies of $G$ to $A$. Its kernel has relative size at least
$1/|A|$. Multiplying by $|A|/|G|$ proves the bound.

The same kernel count works if $G=AB$ with $A$ abelian normal
and $B$ abelian, even when $A\cap B\ne1$. We restrict the
first variable to $A$ and choose representatives in $B$ for
all other cosets. Writing the inputs as $a_i b_i$ with $b_1=1$,
we move the $B$ factors to the right. Their product is trivial
by the exponent sums. The remaining $A$ factors are acted on by
fixed conjugations and give a homomorphism $A^k\to A$.
The same two probability factors prove $D_w(G)\ge1$. This
includes an abelian normal subgroup with cyclic quotient.
In the split case $A\cap B=1$, Levy (2011) proved the bound for
any complement $B$ satisfying it~\cite[Proposition~1.3]{Levy}.
Here the abelian factors may intersect.

\subsection{Polynomial support and cyclic targets}

For a normal subgroup of class two we must also count zeros of
a quadratic map. For elementary abelian targets we use the
following form of Warning's second theorem over the prime field.
See also Hughes~\cite[Lemma~5]{HughesLayers}.

\begin{lemma}\label{lem:support}
Polynomials $P_i$ on $\Fp^s$ of degrees at most $d_i$ with a
common zero have a common-zero fraction at least $p^{-\sum_i d_i}$.
\end{lemma}
\begin{proof}
The indicator $\prod_i(1-P_i^{p-1})$ is nonzero as a function.
Reduce powers by $X^p=X$, preserving values without increasing
degree. A nonzero reduced polynomial of degree $D$ is nonzero
on a fraction at least $p^{-D/(p-1)}$. To see this, induct on
the number of variables from constants. If the degree in the
last variable is $a\le p-1$, its leading coefficient has degree
at most $D-a$ and is a nonzero function by the univariate root
bound applied successively. Where it is nonzero at least $p-a$
last coordinates work. The inequality
$(p-a)/p\ge p^{-a/(p-1)}$ follows by concavity of
$\log(1-a/p)$ between $0$ and $p-1$. Apply the estimate to the
indicator of degree at most $(p-1)\sum_i d_i$.
\end{proof}

The integral polynomial estimate used below also appears in
the companion to Hughes~\cite{HughesLayers}, in
\href{https://github.com/mathdiscoveries/amit-class3-third-layer-rank2/blob/d1a1806fe19dc6c4f297a543834c5f928289119a/AmitClass3Rank2/QuadraticLift.lean}{\texttt{card\_zeros\_quadratic\_ge}}.
We give the argument here, including the passage from arbitrary
groups and the binomial terms in characteristic two.

\begin{lemma}\label{lem:cyclicquad}
Let $U$ be a finite group, $C$ a cyclic group of order $p^a$
written additively and $f:U\to C$ satisfy $f(1)=0$. If
$B(x,y)=f(xy)-f(x)-f(y)$ is a homomorphism in each argument,
then $\Pr(f=0)\ge p^{-2a}$.
\end{lemma}
\begin{proof}
We first reduce to an abelian domain. On $U'$ the map is a
homomorphism, and $f(xz)=f(x)+f(z)$ for $z\in U'$. Reducing
modulo $f(U')$ gives a map on $U/U'$. A zero of this map lifts
with probability $1/|f(U')|$, so the asserted bound for the
abelian quotient suffices.

For abelian $U$ with generators $e_i$ the pullback to integer
coordinates is
\begin{equation}\label{eq:quad}
 \sum_i x_i f(e_i)+\sum_i\binom{x_i}2 B(e_i,e_i)
   +\sum_{i<j}x_i x_j B(e_i,e_j).
\end{equation}
This follows by addition, and we may average over any common
period divisible by the generator orders and $2p^a$. For $p=2$
and some odd $B(e_i,e_i)$ the value is uniform. Indeed, increasing
$x_i$ by $2^j$ changes the value by $2^{j-1}$ modulo $2^j$ for
$1\le j\le a$, pairing the two lifts at every step. Otherwise
\eqref{eq:quad} is represented modulo $p^a$ by an integral
quadratic polynomial $Q$ with zero constant term, using an
inverse of two for odd $p$.

We prove the estimate for such polynomials by induction on $a$.
The case $a=0$ is immediate and $a=1$ follows from
Lemma~\ref{lem:support}. For $a\ge2$, reduce modulo $p$ and
call a zero smooth if its gradient is nonzero. If any smooth
zero exists, the fraction of smooth zeros is at least $p^{-3}$.
Indeed, let $r$ be the rank of the linear part of the gradient.
For $r\ge3$ the singular locus has fraction at most $p^{-3}$,
whereas the zero set has fraction at least $p^{-2}$. For $r\le2$
translate a smooth zero along the kernel of that linear part.
The gradient stays fixed and the change in $Q$ is additive there,
since the polar form vanishes on the kernel. At least a fraction
$1/p$ of these translates are zeros. Each smooth zero lifts with
fraction $1/p$ at every further step, by the nonzero linear
equation on the next digits. Hence the total fraction is at least
$p^{-3-(a-1)}\ge p^{-2a}$.

If every zero is singular, the gradient vanishes at the origin.
On its kernel $Q$ is additive, so the entire zero set modulo $p$
is a subspace, of codimension at most two by
Lemma~\ref{lem:support}. In its inverse image make an invertible
linear change of coordinates modulo $p^a$ lifting a basis change
modulo $p$, then put $x_i=p y_i$ in the constrained coordinates.
This parametrizes that inverse image uniformly. To see that the
resulting polynomial is coefficientwise divisible by $p$, observe
that its linear part vanishes modulo $p$. The remaining homogeneous
quadratic part is zero on all free vectors, so testing basis
vectors and their pairwise sums gives zero coefficients even at
$p=2$. We can now divide by $p$ and apply induction. The cost is
at most a factor $p^2$,
as required.
\end{proof}

\subsection{An abelian supplement to a class-two kernel}\label{sec:criterion}

We return to part~3 of Theorem~\ref{thm:positive}. The idea is to
count first modulo $C=H'$ and then apply the quadratic estimates
on the kernel. Since $G/H$ is abelian, $G'\subseteq H$. If the
quotient is cyclic, we can take $B$ to be the cyclic subgroup
generated by a lift of a generator. In general we choose
representatives in the given abelian supplement $B$.

We restrict $x_1$ to the preimage $K$ in $H$ of $(H/G')[d]$,
an event of probability $|(H/G')[d]|\,|G'|/|G|$. For fixed
cosets modulo $H$ of the other inputs we write $x_i=h_i b_i$
with $b_i\in B$, $b_1=1$ and $h\in K\times H^{k-1}$.
Moving the $b_i$ factors right cancels them by the exponent sums.
The resulting function $f(h)$ is a product of fixed conjugates of
$h_i^{\pm1}$ and lies in $G'$ since $h_1^d\in G'$.

Modulo $C$ this is a homomorphism to $G'/C$, whose kernel $U$
has relative size at least $|C|/|G'|$. On $U$ write $C$ additively.
Then $f(1)=0$ and $f(xy)-f(x)-f(y)$ is a homomorphism in
each argument. Indeed, split the letters of $f(xy)$, reversing
order for inverses, and move all $y$ factors past $x$ factors.
Each correction is a central commutator in $H$ between one factor
from each input. The conjugations are fixed automorphisms of $H$
and class-two commutators are multiplicative in both arguments.

If $C$ is elementary abelian, put $N=U^p[U,U]$ and $L=f(N)$.
The polar map vanishes when either input belongs to $N$, so
$f$ is a homomorphism on $N$ and descends modulo $L$ to $U/N$.
Formula~\eqref{eq:quad} in basis representatives now gives
$\dim(C/L)$ polynomials of degree at most two over $\Fp$.
For $p=2$ the binomial terms vanish on the representatives $0,1$.
Lemma~\ref{lem:support} and the fraction of successful lifts give
a conditional probability at least $|C/L|^{-2}|L|^{-1}\ge |C|^{-2}$.

If $C$ is cyclic and central in $G$, translating $h_1$ by
$z\in C$ preserves $U$ and adds $dz$ to $f$. Apply
Lemma~\ref{lem:cyclicquad} to $f$ modulo $dC$ on $U$ and average
over those translations. The conditional probability is at least
$|C/dC|^{-2}|dC|^{-1}$. Multiplying by the two preceding
probabilities proves \eqref{eq:supplement}. For the stated
elementary abelian criterion, if $p\mid d$ then $(H/G')[d]$
contains $(H/G')[p]$, and otherwise uniformity follows from
Section~\ref{sec:arity}.

\subsection{Class three through order \texorpdfstring{$p^6$}{p to the sixth}}

We now look for subgroups $H$ to which \eqref{eq:supplement}
applies. Write $\gamma_i=\gamma_i(G)$. In class three $G'$ is
abelian by Section~\ref{sec:arity}. A nonabelian finite $p$-group
has noncyclic abelianization by the generating property in
Section~\ref{sec:mass}.

For two generators there is no need to bound the order of the
group. Suppose $G=\langle a,b\rangle$ and let $H=\langle b,G'\rangle$,
normal with cyclic quotient. Modulo $\gamma_3$ the subgroup $G'$
is generated by $[a,b]$ by commutator bilinearity. Thus $H'$ is
generated by $[[a,b],b]$ and is central in $G$. The homomorphism
$b^jG'\mapsto [[a,b],b^j]$ maps $H/G'$ onto $H'$ since $G'$ is
abelian. Hence $|H'/dH'|\le |(H/G')[d]|$, by comparing quotients
by $d$ and using finiteness. The cyclic central case of
\eqref{eq:supplement} now gives the result. This covers both a
third layer of exponent $p$ and the case $b^p\in G'$. Projection
onto the Sylow factors and multiplicativity give the two-generator
assertion for finite nilpotent groups.

The freedom to allow larger exponents matters even for two
generators. For example, consider $1+X,1+Y$ as in
Section~\ref{sec:common}, now over $\mathbb Z/p^2\mathbb Z$
and truncated above degree three. The two basic triple
commutators generate $\gamma_3$. Their degree-three terms
$[Z,X]$ and $[Z,Y]$ have distinct weights and each has a unit
coefficient, so $\gamma_3\cong C_{p^2}\times C_{p^2}$.
This lies outside the third-layer hypothesis of
\cite[Theorem~1]{HughesLayers}.

Next let $|G'|=p^2$. Then $|\gamma_3|=p$ and
$G'=\langle c,\gamma_3\rangle$ for some $c$. The centralizer
$H=C_G(G')$ has index $p$ as the kernel of $g\mapsto[c,g]$.
Conjugating elements of $H$ by $G$ changes them by factors in
$G'$, central in $H$, so fixes their commutators. Thus
$H'\subseteq G'\cap Z(G)=\gamma_3$, the equality following
because $G'$ is noncentral of order $p^2$. Since $H/G'$ is
nontrivial, the criterion applies again.

For $|G|\le p^6$ in class three both $|G'|$ and $|G/G'|$ are
at least $p^2$. Outside the two cases just covered both equal
$p^3$. If the abelianization has an element of order $p^2$,
then it is generated by that element and a lift of a generator
of the quotient by it. The first case applies. Otherwise
$G/G'=C_p^3$.

In this remaining case both $G'/\gamma_3$ and $\gamma_3$ are
elementary abelian. For the first use the alternating commutator
map on $G/G'$ modulo $\gamma_3$, and for the second use
$[c,g]^p=[c,g^p]=1$ for $c\in G'$. Their dimensions are positive
and sum to three. The exterior square of $G/G'$ has dimension
three, so the alternating map into $G'/\gamma_3$ kills a
nonzero exterior vector. Every such vector is decomposable.
After reordering with $A\ne0$,
\[
 A e_1\wedge e_2+B e_1\wedge e_3+C e_2\wedge e_3
 =(e_1-(C/A)e_3)\wedge(Ae_2+Be_3).
\]
For the preimage $H$ of this plane the quotient is cyclic,
$H'\subseteq\gamma_3$ is central of dimension at most two, and
$H/G'$ has dimension two. This proves the bound.

\subsection{The next order in class three}

To handle order $p^7$, we need a further argument when the
centralizer of the derived group has large index. We use disjoint
commutator pairs and count lifts through the third layer, as in
the class-three work of Hughes~\cite{HughesPairs,HughesLayers}.
Write $A=G'$, $C=\gamma_3$,
$W=A/C$, and $R=C_G(A)$. Conjugating elements of $R$ changes
them by factors in $A$, central in $R$. Hence $R'\subseteq Z(G)$.

\begin{lemma}\label{lem:radical}
Let $G$ be a finite $p$-group of class three with $C$ and $W$
elementary abelian of dimensions $h$ and $b\ge2h$ respectively.
Suppose $R'\subseteq C$ and $[A,g]=C$ for every $g\notin R$.
Then $D_w(G)\ge1$ in every arity. The last condition is automatic
for $h=1$.
\end{lemma}
\begin{proof}
With exponent sums normalized we may suppose $p\mid d$, since
otherwise the distribution is uniform. On restricting $x_1$ to
$A$ we need a conditional probability of at least $p^{-b-h}$.
Modulo $C$ the first letter disappears, since $a^p\in C$ for
$a\in A$. As in the class-two proof we
reduce the remaining commutators to disjoint pairs, calling
a pair active if its coefficient is prime to $p$. In $G$ the
collected word consists of $x_1^d$, these paired commutators
to integer powers (including inactive pairs), powers of
$[x_1,x_i]$, and triple commutators to integer powers. Indeed,
perform the changes of variables on the other letters in the
free group modulo its third lower central term. The discrepancy
in class three is a product of triples, since simple triples
generate the third term modulo the fourth.

An active pair with one letter outside the centralizer will
allow us to vary the value over the whole third layer. To count
the exceptional tuples, let $t$ be the number of active pairs and
$[G:R]=p^l$. The event $J$ that both letters in every active pair
belong to $R$ has probability $\delta=p^{-2lt}$. If $P$ denotes
the probability of zero in $W$, we claim that
\[
 P\ge p^{-b}+(1-p^{-b})\delta .
\]
Indeed, a nontrivial character of $W$ turns the commutator map
into a scalar alternating form on $G/A$ modulo $p$. The image
of $R$ has codimension $l$, since $G/R$ embeds by commutation
into $\operatorname{Hom}(W,C)$. This image is isotropic by
hypothesis, so the form has rank at most $2l$ (its matrix has
a zero block on that subspace). Averaging the character on an
active pair gives the fraction of first letters in the radical,
at least $p^{-2l}$, by summing the second letter first.
Independence and character orthogonality give the claim.

On the complement of $J$, condition on all cosets modulo $A$
of letters other than $x_1$. Vary a partner of an active letter
outside $R$ within its coset. This multiplies the output uniformly
over $C$, since commutation of that letter with $A$ surjects
onto $C$ and the coefficient is a unit. All other factors are
unchanged, including triples, which depend only on inputs modulo
$A$. Thus this event contributes $(P-\delta)/p^h$ to success.

On $J$ the output lies in $C$. Its $h$ coordinates are polynomials
of degree at most three over $\Fp$ in independent uniform vectors.
Indeed $x_1^d$ is additive on $A$, and $[x_1,x_i]$ is biadditive.
Active commutators are biadditive on $R$ since $R'\subseteq C$.
Inactive commutator powers factor through the bilinear map to
$W$ followed by the indicated power map $W\to C$. Triples are
triadditive by commutator identities in class three. Thus each
input group ($A$, $R$ or $G$) may be replaced by its abelianization
modulo $p$, since each map is additive in each slot before letter
repetitions. The origin gives zero, so Lemma~\ref{lem:support}
gives a conditional fraction at least $p^{-3h}$. In total we have
\[
 (P-\delta)p^{-h}+\delta p^{-3h}
 \ \ge\ (1-\delta)p^{-b-h}+\delta p^{-3h}\ \ge\ p^{-b-h}.
\]
This also covers $t=0$.
\end{proof}

We can now finish the case $|G|=p^7$. By the two-generator
argument we may assume that at least three generators are needed.
Then $|G/A|\ge p^3$ and $|W||C|\le p^4$. If $|W|=p$, the
alternating commutator form on $G/A$ modulo $p$ has rank two.
Indeed split off a nondegenerate plane. Lifts perpendicular to
it centralize its commutator, since they commute with both
generators modulo $C$. If there were a second orthogonal
nondegenerate plane, each plane's commutator would generate $W$,
forcing $A$ to be central. Thus the radical has codimension two
and centralizes $A$ upon lifting. It follows that $C$ is
elementary abelian of rank at most two, generated by commuting
a lift of a generator of $W$ with the two plane generators.
For the preimage $H$ of an isotropic hyperplane we have
$H'\subseteq C$, and $H/A$ has $p$-rank at least two, so
\eqref{eq:supplement}
applies.

If $|C|\ge p^2$ and $|W|\ge p^2$, both orders are $p^2$ and
$G/A=C_p^3$. The exterior-square argument in the previous
subsection applies unchanged, since $W$ still has dimension
two and $C$ is elementary abelian of dimension two.

It remains to consider $|C|=p$ and $|W|=p^2$ or $p^3$.
Put $[G:R]=p^l$. If $l=1$, then $R'$ lies in $A\cap Z(G)$,
of order $|A|/p$ by the commutator pairing with $G/R$.
For $|W|=p^2$ this gives $|R'|\le p^2$. For $|W|=p^3$
we have $G/A=C_p^3$, so $R/A=C_p^2$ and $R'$ is generated by
one commutator of order at most $p$, since $A$ is central in $R$.
In both cases $R/A$ has $p$-rank at least two and $R'$ is
elementary abelian or cyclic central. Thus \eqref{eq:supplement}
with $H=R$ suffices when $p\mid d$, and uniformity covers the
other case.

For $l\ge2$ and $|W|=p^2$, the embedding into
$\operatorname{Hom}(W,C)$ forces $W=C_p^2$ and the pairing
separates $W$, so $A\cap Z(G)=C$. For $|W|=p^3$ we again have
$G/A=C_p^3$, so $W$ is elementary abelian and $R/A$ cyclic
or trivial, giving $R'=1$. Thus Lemma~\ref{lem:radical} applies
in either case.

For comparison, in class three the arguments give $|\gamma_3|\le p^2$
through order $p^7$ when at least three generators are required.
With two generators $a,b$, $W$ is cyclic, generated by $[a,b]C$,
and $C$ is generated by its two commutators with $a,b$. If
$|W|=p$ these have order at most $p$. Otherwise $|G/A|\ge p^4$,
since a generator of order $p$ in a cyclic decomposition of
$G/A$ would force $W$ to have exponent at most $p$. Again
$|C|\le p^2$. Hence this entire small-order range also follows
from Hughes~\cite[Theorem~1]{HughesLayers}.

\subsection{All groups through order \texorpdfstring{$p^5$}{p to the fifth}}

Finite $p$-groups are nilpotent by induction modulo the nontrivial
centre, whose existence follows from the conjugacy class count.
Each nontrivial lower central factor has size at least $p$ and
the first in a nonabelian group has size at least $p^2$.
The only remaining case through order $p^5$ is class four with
factor sizes $p^2,p,p,p$.

Here $\gamma_3$ centralizes $G'$ since $[\gamma_3,G]$ is central.
The quotient $G'/\gamma_3$ is cyclic, so $G'$ is abelian.
For a generator $c$ of $G'$ modulo $\gamma_3$, the map
$g\mapsto[c,g]\bmod\gamma_4$ is a homomorphism onto
$\gamma_3/\gamma_4$ by the definition of $\gamma_3$. Its kernel
$H$ has index $p$, contains $G'$ and satisfies
$[G',H]\subseteq\gamma_4$. As $H/G'$ is cyclic of order $p$,
modulo $\gamma_4$ the group $H$ is generated by a central
subgroup and one element. Thus $H'\subseteq\gamma_4$ is central
of order at most $p$. The criterion applies and completes the
proof of Theorem~\ref{thm:positive}.

\section{Accumulation points on a fixed group}\label{sec:limitsfixed}

What limits can we obtain by varying the word on a fixed finite
group $G$? Let $S(G)$ be the set of probabilities $\Pr_G(w=g)$
over all words, arities and targets, and $S_1(G)$ the subset with
target $1$. For nilpotent $G$, Ashurst~\cite[Conjecture~6.2.2]{Ashurst}
asks whether every accumulation point of $S(G)$ is the reciprocal
of the order of a verbal subgroup, a subgroup generated by word
values.

Since $G$ has only finitely many subgroup orders, it suffices
for a counterexample to find a limit of distinct accumulation
points. For $E\subseteq\mathbb R$ write $E^{(0)}=E$ and let
$E^{(j+1)}$ be the set of accumulation points of $E^{(j)}$.
Let $\Omega(n)$ count prime factors with multiplicity, with
$\Omega(1)=0$. For a finite group $A$ we write $\exp A$ for
its exponent and $P_d(A)=\langle a^d:a\in A\rangle$ for its
$d$th power subgroup.

\begin{theorem}\label{thm:fixed}
For a finite nilpotent group $G$ the assertion of Ashurst's
Conjecture~6.2.2 holds exactly when $G$ is abelian or has class
two with $G'$ of prime exponent. In every other case even
$S_1(G)$ has infinitely many accumulation points.

In class at most two, with $s=\Omega(\exp G')$, we have
\[
 1/|G'|\in S_1(G)^{(s)},\qquad S(G)^{(s+1)}=\varnothing .
\]
In class at least three, $1/|G'|$ belongs to every positive
finite derivative of $S_1(G)$. For each prime $p$ there is
a finite $p$-group $F$ of class seven for $p=2$ and ten otherwise
such that
\[
 (0,1/|F|)\ \cap\ \bigcap_{j\ge1} S_1(F)^{(j)}\ne\varnothing .
\]
\end{theorem}

\subsection{Strict convergence along a chain of subgroups}

To obtain distinct probabilities converging to a limit we use
products of words on disjoint letters. For a word $v$ let $T_v$
be the mean of the left translation matrices of its values on the
real vector space with orthonormal basis $G$. These averages
commute since the distributions are
invariant under conjugation. Disjoint words multiply their
matrices, and $\Pr_G(v=1)=\tr(T_v)/|G|$ by the regular action.

If $v=[u,z]$ with $z$ a fresh letter, $T_v$ is positive definite.
Indeed, conditional on the conjugacy class of $u$, the elements
$u$ and $zuz^{-1}$ are independent uniform members of that class.
The conditional matrix is $MM^{\mathsf T}$ for the mean translation
$M$ on the class. The identity class has positive probability
and gives the identity matrix. Every eigenvalue is thus in $(0,1]$.
The eigenspace for $1$ consists of vectors fixed by the subgroup
generated by the values, since an average of isometries can fix a
vector only if each fixes it.

Suppose the values of the first $i$ words in a list of this form
together generate $H_i$, with $1<H_1<\cdots<H_s$. Take the product of $m_i\ge1$
disjoint copies of each word. In a common orthonormal eigenbasis
the identity probability is the mean of
$\prod_i\lambda_i^{m_i}$. Sending $m_1,\ldots,m_s$ to infinity
successively keeps only the vectors fixed by the successive
subgroups. At each step the sequence decreases strictly as the exponent
tends to infinity, since the fixed spaces have strictly
decreasing dimensions $[G:H_i]$ and all eigenvalues are positive.
Consequently
\[
 1/|H_s|\in S_1(G)^{(s)} .
\]
In class two take $\exp G'=e_0>e_1>\cdots>e_s=1$ with successive
ratios prime and use $[x^{e_i},z]$, $1\le i\le s$. The subgroups
are $P_{e_i}(G')$ by bilinearity, with strictly increasing
exponents $e_0/e_i$. This gives the asserted lower bound.
For abelian groups use the identity word.

\subsection{Sharing the first letter}

In class $c\ge3$ we can take more successive limits than there
are subgroups by letting copies of $v=[x,y_2,\ldots,y_c]$ share
the letter $x$. The values of $v$ generate $\gamma_c(G)$. The
argument also works with $x$ replaced by $x^d$ whenever the
values still generate a nontrivial subgroup $L$ of $\gamma_c(G)$.
For fixed $x=a$
let $T_a$ average the translations by the values over the remaining
letters. These matrices commute since the values are central.
Fixing all but the last letter gives a homomorphism in that
letter, hence an orthogonal projection after averaging. Since
$y_2=1$ gives the identity matrix, $T_a$ is positive definite.

A block of $m$ copies sharing $x$, with all other letters fresh,
has matrix
\[
 B_m=|G|^{-1}\sum_{a\in G}T_a^m .
\]
In a common orthonormal eigenbasis each eigenvalue of $B_m$
decreases to a \emph{positive} limit, since $T_1$ is the identity.
It is constantly one on the $L$-fixed space and decreases strictly
on each remaining eigenvector, since some $T_a$ then has eigenvalue
less than one. Write $B_\infty$ for the limit.

Now consider $t\ge1$ disjoint blocks of lengths $m_1,\ldots,m_t$.
Letting the lengths tend to infinity one by one shows that
$\tr(B_\infty^t)/|G|$ belongs to $S_1(G)^{(t)}$. Indeed, at
each step strict decrease survives multiplication by all other
factors, including the preceding limits. As $t$ increases these
numbers decrease strictly to $1/|L|$. Positive derivatives are
closed and nested, so $1/|L|$ belongs to every positive finite
derivative of $S_1(G)$.

To reach $G'$ take $L=\gamma_c(G)$ and append $n$ disjoint copies
of $[u,z]$, with $u,z$ two fresh letters in each copy. The matrix
$T^n$ of their product commutes with
all $T_a$ and is positive definite. For fixed $n$ the same
successive limits over the $t$ lengths therefore give
$\tr(B_\infty^t T^n)/|G|\in S_1(G)^{(t)}$. For each $t$ these
values decrease strictly to $1/|G'|$ as $n$ tends to infinity,
since $B_\infty$ is the identity on the $G'$-fixed space and
positive definite elsewhere. This suffices by nesting.

Thus in class at least three, or in class two with $\exp G'$
composite, the second derivative is nonempty. There are infinitely
many first accumulation points but only finitely many subgroup
orders.

\subsection{All limits in class two come from quotients}

For abelian $G$ the nonzero probabilities are $1/|P_d(G)|$,
a finite set. In class two, with $A=G'$ and $e=\exp A$, we
bound the number of iterations by passing to proper quotients.
We claim that
\begin{equation}\label{eq:limitquotient}
 S(G)^{(1)}\subseteq
 \bigcup_{\substack{H=P_a(A)\\ H\ne1}}
  |H|^{-1}\bigl(S(G/H)\setminus\{0\}\bigr).
\end{equation}
Consider a convergent sequence of distinct positive probabilities.
After normalizing the exponent sums as in Section~\ref{sec:arity},
we reduce the alternating matrix on all letters except the first
as in Section~\ref{sec:small}. Here the first input $x$ remains
unrestricted. The word is distributed as $x^d$ times a product
of factors
\[
 [u,v]^a[x,u]^b[x,v]^c
\]
on disjoint pairs of the remaining letters, adjoining a dummy
letter if necessary. Indeed the basis changes act on commutators
by bilinearity, and all powers of the other letters have already
cancelled. On a subsequence the target and $d$ modulo $\exp G$
are fixed. There are finitely many factor types modulo $e$, so
on a further subsequence each multiplicity is constant or tends
to infinity.

Conditional on $x$, the factors are independent in $A$. A repeated
type has identity in its support and its convolution powers tend
to uniform measure on the subgroup generated by that support.
Indeed some convolution power is positive on the entire subgroup,
by finiteness and padding with identities. It has a positive
uniform component, so iteration makes the remaining mass tend to
zero. The subgroup contains $P_a(A)$, by dividing a value at $(u,v)$
by those at $(u,1)$ and $(1,v)$. Let $H$ be the product of $P_a(A)$
over types with diverging multiplicities. Modulo $H$ each such
factor is already uniform on a subgroup, being a homomorphism
of $(u,v)$ for fixed $x$. Its repetitions leave this law unchanged.
Thus the quotient distribution is eventually constant, given by
a single word with one copy of each diverging type. If $H=1$,
this contradicts distinctness. Otherwise the limiting distribution
upstairs is uniform within each $H$-coset, by the convolution
argument. The fixed quotient probability $q$ at $gH$ dominates
each corresponding positive probability at $g$. Hence $q>0$
and the limit is $q/|H|$.
Since a product of power subgroups in $A$ is again a power
subgroup, this proves \eqref{eq:limitquotient}.

Each nontrivial $H=P_a(A)$ strictly reduces $\exp A$ to
$\gcd(e,a)$ in the derived group of $G/H$. Taking accumulation
points commutes with finite unions, so induction gives
\[
 S(G)^{(s+1)}\subseteq
 \bigcup_{\substack{H=P_a(A)\\ H\ne1}}
  |H|^{-1}S(G/H)^{(s)}=\varnothing.
\]
For prime $e$ the only possible $H$ is $A$, and every limit is therefore
$1/|A P_d(G)|$ for some $d$. This subgroup is generated by the values
of $[u,v]x^d$, proving the classification.

\subsection{Accumulation below the average}

We combine the two constructions by making each word a law on
the other direct factor. For $G,w_p$ as in Theorem~\ref{thm:all},
let $p^a$ be the least power of $p$ exceeding the truncation
degree $n$. Then $g^{p^a}=1$ on $G$, since $(1+b)^{p^a}=1+b^{p^a}$ before
passing to the quotient.
Let $H$ be the group of upper unitriangular four-by-four matrices
over $\mathbb Z/p^{a+1}\mathbb Z$. It has class three. Indeed
commutators add superdiagonal depths, and the successive
commutator of $1+E_{12},1+E_{23},1+E_{34}$ is $1+E_{14}$,
where $E_{ij}$ are matrix units. Varying the coefficient of
$E_{12}$ gives the entire last corner. By bilinearity in
successive central factors $[x^{p^a},y,z]=[x,y,z]^{p^a}$ on $H$,
so its values generate a central subgroup of order $p$.

Let $E$ consist of the identity probabilities on $H$ of finite
products of disjoint blocks for $[x^{p^a},y,z]$, sharing $x$
within each block. The block argument gives $1/p\in E^{(j)}$
for every $j\ge1$. Each such product is a law on $G$, while
$w_p$ is a law on $H$ by its commutator lengths. On $F=G^r\times H$
multiply the product by $w_p$ on fresh letters. Independence
across direct factors gives $\Pr_G(w_p=1)^r E\subseteq S_1(F)$.
Positive scaling commutes with taking accumulation points, so
\[
 \Pr_G(w_p=1)^r/p \ \in\ \bigcap_{j\ge1} S_1(F)^{(j)} .
\]
Since $D_{w_p}(G)<1$, we can choose $r$ so that $D_{w_p}(G)^r |H|<p$.
The displayed point then lies strictly below $1/|F|$, proving
Theorem~\ref{thm:fixed}.

\subsection{Density and the denominators of limits}

Even when all the derivatives of $S(G)$ are nonempty, nilpotence
restricts the denominators of the limits. The following dichotomy
settles Ashurst's density
conjectures~\cite[Conjectures 6.2.3 and 6.2.4]{Ashurst}.

\begin{theorem}\label{thm:density}
If $G$ is finite nilpotent, then
$\overline{S(G)}\subseteq\mathbb Z[1/|G|]$. In particular
$S(G)$ is nowhere dense. If $G$ is finite and not nilpotent,
then $S(G)$ is dense in $[0,1]$.
\end{theorem}

\begin{proof}
If $G$ is nonnilpotent, long commutators almost always give $1$,
yet their values generate a fixed nontrivial subgroup. Indeed,
let $H\ne1$ be the stable term of the lower central series.
For large $n$ the values of $v_n=[x_1,\ldots,x_n]$ generate $H$.
The values of each
simple commutator are closed under conjugation, so the commutator
product identity gives this generation assertion by induction.
Yet $\Pr_G(v_n\ne1)\le(1-1/|G|)^n=\epsilon_n$, since one identity
input suffices. For fixed $n$ take a product of $m$ disjoint
copies, starting at $m=0$ with the identity word. Its distribution
tends to uniform on $H$ as $m$ grows, by the convolution argument
above, which also works on nonabelian groups. Each point probability
changes by at most $\epsilon_n$ in one step, by coupling consecutive
products. At target $1$ these probabilities go from $1$ towards
$1/|H|$, and at any fixed target in $H\setminus\{1\}$ from $0$
towards $1/|H|$. The first crossing of each intermediate value
approximates it within $\epsilon_n$, giving density as $n$ grows.

For nilpotent groups the point is that on each Sylow $p$-subgroup
word maps have bounded polynomial degree. We first show that
for fixed $p,r,D$ every limiting distribution of $r$ polynomials
of degree at most $D$ on uniform vectors over $\Fp$ has masses
in $\mathbb Z[1/p]$, even when the number of variables varies.
We use
the following result of
Kaufman and Lovett~\cite[Theorem~2 in the author version]{KL}.
Over a fixed prime field, if a degree-$D$ polynomial $P$ has
$|\mathbb E\exp(2\pi\mathrm i P/p)|\ge\eta>0$, it is a function
of boundedly many polynomials of smaller degree, with the bound
independent of the number of variables. There is no restriction
$D<p$.

We induct on $D$ for all $r\ge1$ at once, starting with constants.
For a scalar output with nonuniform limit, some nonzero scalar
multiple has bias bounded away from zero by Fourier inversion.
Pass to a subsequence of fixed degree. If it is $D$, apply the
cited theorem and absorb the scalar into the outer function.
Pass again so the number of lower-degree polynomials and the
outer function are fixed, and the joint distribution of these
polynomials converges. Induction and summing over fibres prove
the claim. Smaller degrees follow directly by induction and the
uniform limit is immediate.

For a vector output $Y$ take one representative $\lambda$ from
each line in the dual of $\Fp^r$. For every $y\in\Fp^r$,
\[
 \sum_\lambda \Pr(\lambda Y=\lambda y)
 =\frac{p^{r-1}-1}{p-1}+p^{r-1}\Pr(Y=y),
\]
by counting lines annihilating $Y-y$. The scalar case applied
to these projections proves the induction step.

Now let $G$ be a finite $p$-group. Its regular representation
over $\Fp$ can be made upper unitriangular. On any nonzero
quotient space the number of fixed vectors is divisible by $p$
by orbit counting, so a full invariant flag with trivial actions
on successive factors follows by induction. Parametrize $G$
bijectively by $\Fp^a$ for $|G|=p^a$. Each entry of an input
matrix or its inverse is a polynomial of degree at most $a(p-1)$
by interpolation. In a product of such matrices a term uses at
most $|G|-1$ strictly upper triangular entries, since each
increases the matrix index. Hence all word entries have degree
at most $(|G|-1)a(p-1)$, independently of word length and arity.
For a convergent sequence of probabilities fix the target along
a subsequence and pass to a convergent subsequence of the matrix
distributions. The polynomial assertion applies to the entries.

Finally a finite nilpotent group is the product of its Sylow
subgroups. Take subsequences on which the probabilities in all
factors converge. Their product belongs to $\mathbb Z[1/|G|]$,
a countable set. Thus the closure has empty interior.
\end{proof}

\section{Limits of the constructions}\label{sec:limits}

How far can we lower the class or the arity? For the class we
first give an obstruction specific to the last-degree construction.

\subsection{A restriction on last-degree words through class six}

Let $P$ be the unmodified binary group of Section~\ref{sec:common}
truncated at $n\ge2$, and allow any quotient by a subgroup of
$P_n$. For products of length-$n$ commutator trees with arbitrary
word substitutions, repetitions and inverses, only first projections
matter, and substitutions act linearly there. Let $M$ be the
binary logarithm of the order below degree $n$, and let
$l_b=\ww(n-b,b)$. Before the final quotient the value has at most
$l_b$ coordinates of weight $b$ by Lemma~\ref{lem:primitive}.
After fixing the first row of the inputs these are homogeneous
polynomials of degree $b$ in the second row. The weights $0,n$
vanish for ordinary brackets of length at least two.

If the last quotient map has rank $h$ on $L_n$, take $h$
independent scalar equations for zero there. Row reduce their
coefficients with weights ordered largest first. A pivot at
weight $b$ gives an equation of degree at most $b$ in the second
row, with at most $l_b$ such pivots. All equations vanish on the
zero second row. Lemma~\ref{lem:support} bounds the negative
binary logarithm of the conditional probability by
$h+\sum_{b=1}^{n-1}(b-1)l_b$. The group log order is at least
$M+h$. The values from \eqref{eq:witt} and \eqref{eq:primitive} are
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
$n$ & 2&3&4&5&6&7\\
\midrule
$M$ & 2&5&7&13&19&30\\
$\sum_{b=1}^{n-1}(b-1)l_b$ & 0&1&3&9&18&45\\
\bottomrule
\end{tabular}
\end{center}
Through class six the last row is smaller than $M$, proving
Amit's bound in this model. At seven the comparison is inconclusive.
Part~I uses relations below the last degree and a word involving
both degrees six and seven.

\subsection{Unrestricted minima}

Over finite nilpotent groups the minimum arity for failure is
between 3 and 38 inclusive, and the minimum class is between
3 and 7 inclusive. These are separate questions. By
\eqref{eq:ternary} a ternary failure requires a nonabelian derived
subgroup and hence class at least four. By Theorem~\ref{thm:positive}
every $p$-group counterexample has order at least $p^6$. In class
three a failure requires at least four variables and, for a
$p$-group, at least three generators and order at least $p^8$.
The criteria \eqref{eq:blocked} and \eqref{eq:central} decide
individual lifting questions. Our bounds leave the unrestricted
minima for order, arity and class undetermined.

\section*{Reproducibility}

The accompanying \texttt{verify.py} uses only the Python standard
library and exact arithmetic. Its first part computes the primitive
and relation ranks in class seven, multiplies the lifted relators,
forms the subgroup of size 4096, checks the cyclic tests and
Boolean identities, and evaluates the two character sums and the
central quotient. It compares quadratic elimination with direct
sums on all simple graphs through five vertices. On the dihedral
group of order 16 it checks the prefix formula against all lifts
for $x_1^2[x_2,x_3][[x_1,x_2],x_3]$ and
$x_1^2[x_2,x_3][[x_1,x_2],x_4][x_2,x_4]$, obtaining 1408 and
22528 solutions respectively.

The second part checks the class-eight relators by truncated group
multiplication, all successive ranks, the field test on 16384
row pairs, the 26 coefficient arrays and 4096 colouring ranks.
It checks the bivariate dimension formulas by multiplying the
ordered-product series. It also checks the costs in
\eqref{eq:cost} and \eqref{eq:largecost}, the identity for
the commutative image of \eqref{eq:frobenius} at the three
primes using it, the rational comparisons and the numerical
restrictions on the constructions. For class ten it also checks
the alternating pattern ranks at the exceptional characteristics,
the lower-layer costs and both probability formulas at the
finite comparison points. The infinite ranges use monotonicity
in Sections~\ref{sec:comparison} and~\ref{sec:ten}. The program
does not enumerate the large groups, expand the full words or run
the optional lexicographic searches. The evaluation, filtration,
lifting and universal lower-bound arguments are mathematical
proofs.

\section*{Formalization}
The accompanying Lean~4 archive \texttt{Amit-lean4-v204.tar.gz}
proves all numbered theorems, propositions and lemmas in this paper
(Theorems~1.1, 1.2, 1.3, 14.1 and~14.2, Propositions~4.2 and~10.1,
and Lemmas~2.1, 4.1, 9.1, 10.2, 12.1, 12.2, 13.1, 13.2 and~13.3).
The archive's \texttt{SCOPE.md} records the exact Lean entry points,
hypotheses and types for each numbered statement, and separately
tracks auxiliary claims and unnumbered examples (such as the
independent class-eight binary constructions and illustrative finite
checks in \texttt{verify.py}, which remain outside the numbered
statements). The archive's internal manuscript digest corresponds
to release~\texttt{v2.0.3}; every numbered statement is verbatim
identical here.

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, Lean 4 formalization, verification scripting, and manuscript drafting.

\end{document}